\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=27mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\pdftrailerid{}
\usepackage{xcolor,fancyhdr,microtype,hyperref}
\definecolor{ink}{HTML}{153247}
\definecolor{teal}{HTML}{006862}
\definecolor{fade}{HTML}{526A74}
\hypersetup{hypertexnames=false,colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={Rank-Unimodality of Composition Ideals in Generalised Subword Order},
  pdfauthor={Baris Ari (research direction)},
  pdfsubject={A proof of Vatter's Conjecture 2.6},
  pdfkeywords={compositions, rank-unimodality, layered permutations, generalised subword order}}
\fancypagestyle{first}{\fancyhead{}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.6ex plus -0.5ex minus -.3ex}%
  {1.15ex plus .2ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2.2ex plus -.4ex minus -.3ex}%
  {.85ex plus .2ex}{\normalfont\large\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{paper}{6pt plus 2pt}{6pt plus 2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\coef}[1]{[x^{#1}]}
\newcommand{\wt}[1]{\lvert #1\rvert}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\D}{\mathcal D}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\cc}{\mathcal C}
\newcommand{\notehead}[1]{\par\smallskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\code}[1]{\texttt{#1}}
\numberwithin{equation}{section}
\setlist{leftmargin=1.6em,topsep=4pt,itemsep=3pt,parsep=0pt}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{first}
{\noindent\color{ink}\fontsize{21}{24}\selectfont\bfseries
Rank-Unimodality of Composition Ideals\\
in Generalised Subword Order\par}
\vspace{6pt}
\noindent{\large\color{teal}A proof of Vatter's Conjecture 2.6}\par
\vspace{9pt}
\noindent\textbf{Baris Ari}\enspace Independent Researcher, BarisLabs\hfill
{\small\color{fade}22 December 2026}\par
\noindent{\small\color{fade}Research direction by Baris Ari. See the statement of AI contributions on
page~\pageref{sec:verification}.}\par
\vspace{2pt}
\noindent{\color{teal}\rule{\textwidth}{.7pt}}
\begin{list}{}{\setlength{\leftmargin}{1.2em}\setlength{\rightmargin}{1.2em}}
\item\small
\textbf{Abstract.}
For a finite composition let $f_k$ count its distinct generalised subwords
of weight $k$. We prove that these counts are unimodal, resolving Vatter's
Conjecture~2.6. If $k\ge2$ lies in the support and $f_k\le f_{k-1}$,
then $f_j/f_{j-1}$ is nonincreasing from $j=k$ to the end of the support.
We prove this by induction together with a sign rule for geometrically
weighted differences. Splitting at a maximum in both orders lets the two
sides compensate for one another. We give exact certificates for the local
inequalities and a Lean formalisation of the unrestricted theorem.
\end{list}

\section{The result}\label{sec:intro}
A composition is a finite list of positive integers. We also allow the empty
list. Its weight is the sum of its parts. A list $(u_1,\ldots,u_r)$ \emph{fits}
a host $X=(x_1,\ldots,x_s)$ if there are positions $i_1<\cdots<i_r$ with
$u_j\le x_{i_j}$ for every $j$. Write $f_k(X)$ for the number of distinct
lists of weight $k$ that fit. Different choices of the positions give no
extra multiplicity. Thus $(2,1,2)$ admits both $(1,1)$ and $(2)$ at weight
two. There are three ways to place $(1,1)$ and two ways to place $(2)$,
but the count is two. Put
\[
  F_X(x)=\sum_{k\ge0}f_k(X)x^k,\qquad C_k(X)=\sum_{i=0}^k f_i(X).
\]
We use zero coefficients outside the support, including at negative indices.
All ranks from zero through $\wt X$ are positive. Starting with $X$, one can
decrease the last part by one, removing it if it becomes zero.

\begin{theorem}\label{thm:main}
For every composition $X$, writing $f_i=f_i(X)$, one has
\begin{equation}\tag{O}\label{eq:O}
 k\ge2,\qquad f_k\le f_{k-1}\quad\Longrightarrow\quad
                    f_{k-1}f_{k+1}\le f_k^2 .
\end{equation}
In particular the principal downset of $X$ is rank-unimodal.
\end{theorem}

Indeed, a nonempty host has $f_0=f_1=1$. From rank two there are strict
increases until the first nonincrease, if any. From then on the successive
ratios cannot increase, by repeated application of \eqref{eq:O}. The empty host is
immediate. The starting rank matters. Even within the positive ranks, the
host $(2,2,2,2)$ has counts $1,1,2,3,5,7,7,4,1$ starting at zero.
Here $3^2<2\cdot5$ on the rising side.

\begin{corollary}
The principal downset of every layered permutation is rank-unimodal.
\end{corollary}
\begin{proof}
Replace each part by a decreasing block of that length, taking direct sums.
Ascents separate the maximal decreasing blocks. Choosing a subsequence
retains any allowed number of entries in each block, with unused blocks
omitted. This gives exactly the fitting relation and preserves weight as
length, including the empty pattern.
\end{proof}

\newpage
\subsection{Context and proof strategy}
Vatter asked about the age of a composition in his dissertation
\cite[Question~3.4.3]{Thesis} and returned to the problem in
\cite[Conjecture~2.6]{Vatter}. The correspondence with layered permutations
is classical \cite[\S7.2]{SV}. Sagan's componentwise result
\cite[Theorem~3.3(b)]{Sagan} gives the decreasing case, since the first
positions suffice, and reversal gives the increasing case.

Chen \cite[Theorems~1.1--1.3 and Corollary~1.4]{Chen} proved unimodality
for hosts of at most six parts and obtained log-concavity after a strict
fall for restricted families. Zhanhe Zhang \cite{Z} studied one-descent
families. Yibo Zhang and Zhanhe Zhang \cite[Theorem~1.1]{ZZ} proved
unimodality for all hosts with at most one descent and all bitonic hosts.
Other reports treat alternating pairs \cite{Yonezu}, at most seven parts
\cite{Seven}, and $\wt X-2\max X\le13$ \cite{Reimu}. Research notes
\cite{Flare} cover the alphabet $\{1,M\}$ and certain recursive extensions.
Our binary argument needs the stronger sign rule \eqref{eq:G}. We derive
all the mathematical inputs we use.

Why is a split at a maximum difficult? One side can already be falling
while the other is still rising. We first prove that the cumulative counts
are log-concave. This controls the ordinary counts up to a largest part.
On its own, cumulative log-concavity cannot rule out a later valley.
For instance, $1,1,2,4,3,4,1$ has log-concave partial sums
$1,2,4,8,11,15,16$.

To control later ranks we strengthen the induction. At parameter $b=0$
we test ordinary differences. As $b$ increases we include earlier ranks
with weights given by powers of $b$ and adjust the comparison rate.
A correction to the constant coefficient confines the error from a maximum
to finitely many degrees. A cut on each side then divides a coefficient sum
into two outer regions and a rectangle. When one arm grows too quickly
for this argument alone, we combine the two orders of the split. The
difficult ratio is replaced by a weighted average where both orders contribute.

Sections~\ref{sec:counts}--\ref{sec:pair} reduce the theorem to two lemmas
proved in Sections~\ref{sec:windows}--\ref{sec:payment}. Appendices~\ref{app:binary}--\ref{app:check}
give the binary case, a falling-rank bound and the finite arithmetic.

\section{Counts at and before a maximum}\label{sec:counts}

\subsection{Two identities}
Write $T_d$ for the prefix strictly before the last position of $T$ able to
receive $d$. When no position is eligible, use the zero polynomial for that
prefix. This is different from $F_\varnothing=1$. Moving the last letter to the
last eligible position gives
\begin{equation}\label{eq:last}
 F_T=1+\sum_{d=1}^{\max T}x^d F_{T_d},\qquad
 F_{Tu}-F_T=\sum_{d=1}^{u}x^d(F_T-F_{T_d}).
\end{equation}
Write $\max\varnothing=0$. For a positive integer $M$ bounding all parts, put
\[
 S=x+\cdots+x^M,\quad K=S-1,\qquad P_H=1+KF_H=F_{HM}-F_H .
\]
Thus $P_H$ has nonnegative coefficients and zero constant term. We call it the
\emph{gain} from appending $M$. We learned the maximum decomposition
from \cite[Lemma~2.1]{ZZ}. See also \cite[Theorem~4.3]{Chen} for arbitrary
arms and \cite[Proposition~3.1]{Z} for a one-descent core. It reads
\begin{equation}\label{eq:max}
 F_{HMY}=F_H+P_H F_Y=F_Y+P_Y F_H,\qquad P_{HMY}=P_H P_Y .
\end{equation}
In a word fitting $HMY$ but failing to fit $H$, take the shortest initial segment that
fails. Its last part can be placed at $M$ and all remaining parts must fit
$Y$. Such initial segments are precisely the new words in $HM$. The split
of the output is unique. The other identities follow by substitution.
In particular, if $X=G_0 M G_1 M\cdots M G_r$, then
$P_X=\prod_{j=0}^{r} P_{G_j}$, with the same $M$ throughout.
As $P_X=1+KF_X$ and $K\ne0$, permuting the gaps, including both ends,
preserves $F_X$.

\subsection{Cumulative ratios}
We extend the cumulative part of the monotone-host argument
of \cite[Theorem~3.1 and (3.3)]{ZZ} by telescoping over prefixes.

\begin{lemma}\label{lem:cum}
The ratios $\ell_i(T)=C_i(T)/C_{i-1}(T)$, $i\ge1$, are nonincreasing in
$i$ and nondecreasing under extension of a prefix. They lie in $[1,2]$.
In particular $f_i(T)\le\ell_i(T) f_{i-1}(T)$ for $i\ge2$.
\end{lemma}
\begin{proof}
Induct on length, starting with the empty host. For $T=Xu$, summing
\eqref{eq:last} gives
\[
 \frac{C_n(T)}{C_n(X)}
 =1+\sum_{d=1}^{\min(u,n)}
 \frac{C_{n-d}(X)}{C_n(X)}
 \left(1-\frac{C_{n-d}(X_d)}{C_{n-d}(X)}\right).
\]
Each summand enters nonnegatively. Both factors are nondecreasing in $n$ by
the induction hypotheses on $X$ and its prefixes. This proves the prefix
comparison up to and including $T$.

Assume now that the successive ratios on $T$ are nonincreasing through
$\ell_{n+1}$, starting with $n=0$. Put $\lambda=\ell_{n+1}(T)$ and
$G_i(U)=C_{i+1}(U)-\lambda C_i(U)$ on each prefix $U$. The positive
parts $G_i(U)_+$ are nondecreasing in the prefix, by the comparison just
proved and inclusion, also at $i=-1$. The fictitious prefix has zero counts.
For $-1\le i\le n$, put $U_i=T_{n+1-i}$. These prefixes are nested in
increasing order. By \eqref{eq:last},
\[
 f_{n+2}(T)-\lambda f_{n+1}(T)
 =\sum_{i=-1}^{n}\big(G_i(U_i)-G_{i-1}(U_i)\big).
\]
The partial sum through $i$ is at most $G_i(U_i)_+$. Indeed the preceding
sum is at most $G_{i-1}(U_i)_+$, which cancels if $G_{i-1}(U_i)\ge0$.
Otherwise $G_i(U_i)\le G_{i-1}(U_i)$ since its ratio factor is at least
as negative and its cumulative multiplier at least as large. The first
step uses $G_{-2}=0$. The final bound is $G_n(T)_+=0$, proving the next
comparison. The upper bound follows from $\ell_1\le2$. Subtracting the
inequality $C_{i-1}\ge\ell_i C_{i-2}$ from $C_i=\ell_i C_{i-1}$ gives the
last assertion.
\end{proof}

\subsection{Removing the cap}
\begin{lemma}\label{lem:centre}
Allow one central position in $H\,\infty\,Y$ to receive any positive
integer. The resulting counts $g_i$ have nonincreasing ratios from
$i=2$ and are nondecreasing. In $HMY$ the ordinary ratios are
nonincreasing from two through $M+1$, and at least one through $M$.
\end{lemma}
\begin{proof}
Use \eqref{eq:max} coefficient by coefficient with
$K_\infty=x/(1-x)-1$. For the two arm profiles $h=F_H$ and $y=F_Y$,
write $P_h=1+K_\infty h$, and similarly for $y$. Then
\[
 G=h+y+K_\infty hy,\qquad
 F_{HMY}=G-\frac{x^{M+1}}{1-x}hy .
\]
If one arm is empty, the positive ranks of $G$ are the cumulative counts of
the other arm. Otherwise merge the two nonincreasing lists of cumulative
ratios from Lemma~\ref{lem:cum}, keeping the first two entries, both two,
from different lists. For $k\ge2$ take the first $k$ entries, $u$ from $H$
and $v$ from $Y$. Name the arms so the last selected ratio $\theta$ comes
from $Y$. Write $D=1-\theta x$, $A=Dh$, $B=Dy$.
Then $A_i\le0$ for $i>u$, $B_j\le0$ for $j>v$, and
$\sum_{j=0}^v B_j=0$. Moreover
\[
 (P_h)_i=(2-\ell_i(H))C_{i-1}(H)\quad(i\ge1)
\]
shows that $DP_h$ is nonnegative through $u$, and likewise $DP_y$ through $v$.
Indeed the first factor is nondecreasing and the previous cumulative ratios
are at least $\theta$.

At $n=k+1$ the two outer regions $i>u$ and $j>v$ are disjoint on $i+j\le n$.
The standalone terms $DA, DB$ lie in those regions because $u,v\ge1$.
The remaining rectangle uses only positive degrees of $K_\infty$, all of
coefficient one. Consequently
\[
 \coef n D^2G=\sum_{i>u}A_i(DP_y)_{n-i}
 +\sum_{j>v}B_j(DP_h)_{n-j}
 +\left(\sum_{i=0}^u A_i\right)\left(\sum_{j=0}^v B_j\right)\le0 .
\]
Minimising the quadratic in $\theta$ gives $g_k^2\ge g_{k-1}g_{k+1}$.
The counts are eventually constant and positive, so the ratios cannot drop
below one. Restoring the cap first subtracts one at degree $M+1$, proving
the finite assertion.
\end{proof}

\section{Two simultaneous induction statements}\label{sec:induction}

For a ceiling $M\ge3$ let $[M]_b=1+b+\cdots+b^{M-1}$. For $0\le b\le1$ set
\begin{equation}\label{eq:path}
 a(b)=\frac b3+\frac{19b^2}{60},\qquad
 t=1+a(b),\qquad \delta=t-b,\qquad
 \gamma_b=\frac{b^M}{[M]_b-b^M}.
\end{equation}
Use $\D_{b,l}=(1-lx)/(1-bx)$ and write
\[
 A^T=\D_{b,t}(F_T+\gamma_b),\qquad
 A_i^T=f_i(T)-\delta\left(\sum_{r=0}^{i-1}b^{i-1-r} f_r(T)+b^{i-1}\gamma_b\right)
 \quad(i\ge1).
\]
The indeterminate in formal power series is $x$. Subscripts on a series
denote coefficients. We prove \eqref{eq:O} by induction on weight together with
\begin{equation}\tag{G}\label{eq:G}
 i\ge2,\qquad A_i^T\le0\quad\Longrightarrow\quad A_{i+1}^T\le0
\end{equation}
for every $b$ and every $M\ge\max(3,\max T)$. At $b=0$ this already
prevents a rise following a nonincrease from rank two. The stronger
\eqref{eq:O} lets us make the same test against any fixed ratio below
one. We will need that freedom when an arm of a split is falling.

There are two reasons for the parameters. The curve in \eqref{eq:path}
keeps $\delta$ between $13/20$ and one and allows the coefficient bounds
in Section~\ref{sec:rates}. We explain the need for curvature in those bounds
at the end of that section. The correction is forced by a useful cancellation.
Indeed
\begin{equation}\label{eq:J}
 G_b=\frac{1-\gamma_b K}{1-bx},\qquad J=(1-tx)G_b
\end{equation}
are polynomials of degrees at most $M-1,M$, respectively.
For $b>0$, $\gamma_b K(1/b)=1$ and
$(G_b)_i=\gamma_b\sum_{d=i+1}^M b^{i-d}$ for $0\le i<M$.
At zero $G_b=1$. In particular $G_b\ge0$ coefficientwise. Equations
\eqref{eq:last} and \eqref{eq:max} now give
\begin{align}
 A^{HMY}&=A^H P_Y + J F_Y,\qquad
 L^H:=\D_{b,t}P_H=J+K A^H,                                    \label{eq:filter}\\
 A_i^T&=\sum_{d=1}^M A_{i-d}^{T_d}\qquad (i>M,\ \max T=M).       \label{eq:columns}
\end{align}
The correction thus cancels in \eqref{eq:columns}. On nonempty hosts $A_1=1-\delta(1+\gamma_b)\ge0$ because
$b^M/[M]_b\le b/M\le b-a(b)$. If $f_2=2$, then
$A_2\ge 2-t>0$ by the recurrence
\begin{equation}\label{eq:rec}
 A_i=bA_{i-1}+f_i-t f_{i-1}\qquad(i\ge2).
\end{equation}
The other nonempty hosts have only unit parts or have just one part.
Their rank counts are all ones on the support. We call such profiles
\emph{constant}.

\subsection{Consequences available on lighter hosts}\label{sec:lighter}
At each host it suffices to prove \eqref{eq:G} at the least eligible ceiling
for the whole parameter interval. In fact it then follows that
\begin{equation}\label{eq:post}
 A_i\le0,\quad i\ge2 \quad\Longrightarrow\quad f_{i+1}\le t f_i .
\end{equation}
If $A_i(0)\le0$, use \eqref{eq:G} at zero. Otherwise continuity gives
a parameter $z\in[0,b]$ at which $A_i(z)=0$. Use \eqref{eq:G} and
\eqref{eq:rec} at $z$, then $a(z)\le a(b)$. Both \eqref{eq:post} and
\eqref{eq:G} hold for any smaller nonnegative correction. Nonpositivity at
the smaller correction implies nonpositivity at the larger one. Apply
\eqref{eq:post} there and then \eqref{eq:rec} with the smaller correction.
Larger ceilings give smaller corrections. Hence all lighter hosts in a
split can use the same $M$.

Here is a prefix observation used repeatedly. On a complete chain of prefixes satisfying
\eqref{eq:G}, the positive parts of $A_i$ are nondecreasing under extension.
The final extension can even be to a host on which the rule is still to be
proved. Indeed, for $T\to Tu$, the change at $i$ is
\begin{equation}\label{eq:appendA}
    \sum_{d=1}^u (A_{i-d}^{T}-A_{i-d}^{T_d}).
\end{equation}
Use the same correction also on an absent prefix, whose ordinary enumerator
is zero. At rank zero all actual values coincide and dominate the absent
one. At one the value on any nonempty host dominates those on the empty
and absent hosts. When $A_i^T>0$ for $i\ge2$, all earlier values from
two are positive. Induction on $i$ therefore makes every summand
nonnegative. This proves the observation. It applies also to other fixed
parameters with the same sign rule whenever rank one on a nonempty host
is constant along the chain and dominates the empty and absent values.

We record the extra flexibility in the rate. On lighter hosts, for
$b<l\le t$, the coefficients
\[
 A'_i=\coef i\D_{b,l}(F+\gamma_b)
\]
satisfy \eqref{eq:G} and \eqref{eq:post} with $l$ in place of $t$.
For $l<1$, the ordinary differences $f_i-l f_{i-1}$, from two, stay
nonpositive once nonpositive by \eqref{eq:O} and full support.
Smoothing them by \eqref{eq:rec} from the nonnegative first coefficient
gives both assertions. Empty hosts are immediate.

For $1\le l\le t$ choose $z\le b$ with $l=1+a(z)$. Put $S_u=[M]_u$
and $D_u=S_u-u^M=(2-u)S_u-1$. We claim
\begin{equation}\label{eq:transport}
          0\le \gamma_b-\gamma_z\le(b-z)(1+\gamma_z).
\end{equation}
Indeed $\gamma_u/(1+\gamma_u)=u^M/S_u$ increases with $u$, as seen by
taking reciprocals for $u>0$. Also $S_b\ge(1+b-z)S_z$. At $M=3$ the
excess is $(b-z)(b-z^2)$, and each further monomial contributes
$b^j-(1+b-z)z^j\ge(b-z)(1-z)z^{j-1}$. Thus
\[
 (1+b-z)S_zD_b-S_bD_z
 = S_b-(1+b-z)S_z+(b-z)(1-b)S_bS_z\ge0 .
\]
Divide by $D_b D_z$ and use $S_u/D_u=1+\gamma_u$.

Keeping $l$ fixed, write $A'(u)=\D_{u,l}(F+\gamma_u)$. At $i\ge1$,
\begin{align*}
 A'_i(b)={}&A'_i(z)+(b-z)\sum_{j=1}^{i-1}b^{i-1-j}A'_j(z)\\
 &+b^{i-1}\big((b-z)(1+\gamma_z)-(l-b)(\gamma_b-\gamma_z)\big).
\end{align*}
The last line is nonnegative by \eqref{eq:transport} and $0<l-b\le1$.
On a nonempty host $A'_1(z)\ge0$. If $A'_i(z)>0$ for $i\ge2$, all terms
from two through $i$ at $z$ are positive by \eqref{eq:G}, so $A'_i(b)>0$.
By contraposition, \eqref{eq:post} at $z$ gives the same ordinary comparison
at $b$ with rate $l$. Now \eqref{eq:rec} gives the sign rule.
The prefix observation applies at this fixed pole and rate as well.

\subsection{A putative first failure}
The empty host and constant profiles satisfy \eqref{eq:O} since their
supported counts are all one. For \eqref{eq:G}, the increment
$f_i-t f_{i-1}$ in \eqref{eq:rec} is nonpositive for every $i\ge2$
on these hosts. Thus $A_i\le0$ implies $A_{i+1}\le0$.
Appendix~\ref{app:binary} proves them when the maximum is at most two,
with least ceiling three. Let $X$ be a least-weight failure, of actual
maximum $M\ge3$. At a failing rank $k$ put $n=k+1$. For a failure of
\eqref{eq:G} take the offending parameter at the least ceiling. For a
failure of \eqref{eq:O} take $b=0$, so $t=1$, and set
$\rho=f_k/f_{k-1}\in(0,1]$. Full support justifies this ratio. In both cases
\begin{equation}\label{eq:fail}
 A_k^X\le0,\qquad A_{k+1}^X>A_k^X,\qquad
                    \coef n (1-\lambda x) A^X>0 ,
\end{equation}
where the last inequality holds for all $\lambda\ge0$ in \eqref{eq:G},
and for $\lambda\ge\rho$ in \eqref{eq:O}. In the latter case
$f_{k+1}-f_k>\rho(f_k-f_{k-1})\ge f_k-f_{k-1}$.
If $\rho=1$ all nonnegative $\lambda$ work.

For a nonempty lighter host $H$ let $p$ be the last positive degree of
$A^H$ from degree two, with default $p=1$. This exists by finite support
of $F_H$ and the formula for $A_i^H$. Prefix comparison on $H\to HM$
gives $L_i^H\ge0$ through $p$ whenever $HM$ is lighter than or equal
in weight to $X$. Set
\begin{equation}\label{eq:Z}
 V_i^H=-A_i^H\ind_{i>p},\qquad Z_i^H=V_i^H-b V_{i-1}^H\ge0.
\end{equation}
The first term beyond $p$ is nonnegative by definition, and the later
terms equal $t f_{i-1}(H)-f_i(H)$ by \eqref{eq:rec} and \eqref{eq:post}.

\subsection{Where a failure can occur}\label{sec:early}
We prove the stronger local implication
\begin{equation}\label{eq:early}
               A_i^T\le0\quad\Longrightarrow\quad A_{i+1}^T\le A_i^T
\end{equation}
on an initial range. First take any host of maximum $M$, $2\le i\le M$,
and denote its ranks by $h$. At a nonpositive test,
$u=h_i/h_{i-1}\le t$. Indeed the earlier ratios from rank two are
at least $u$ by Lemma~\ref{lem:centre}. If $u>t$, then $A_1\ge0$
and \eqref{eq:rec} give $A_i>0$. Since the earlier heights are
at most $h_i$, each tilted difference from two through $i$ is at least
$(u-t)h_i$. Iterating \eqref{eq:rec} gives
\[
 A_i\ge (u-t)h_i\sum_{j=0}^{i-2} b^j,\qquad
 (1-b)(-A_i)\le(t-u)h_i .
\]
This includes $b=1$. The next tilted difference is at most $(u-t)h_i$,
giving \eqref{eq:early}.

At $i=M+1$ for an interior maximum $T=HMY$, use the unrestricted centre of
Lemma~\ref{lem:centre} with the same correction. Its ordinary losses upon
capping at $i,i+1$ are $1,3$ since $H,Y$ are nonempty. Hence
\[
 A_i=A_i^\infty-1,\qquad A_{i+1}=A_{i+1}^\infty-3+\delta .
\]
The preceding proof works on the unrestricted counts $g$ at every index from two.
If $A_i^\infty\le0$ we are done. If $0<A_i^\infty\le1$ and
$u=g_i/g_{i-1}\le t$, the next ordinary difference is nonpositive.
In the remaining case $u>t$, both most recent differences are positive.
As $g_{i-1}\le2g_{i-2}$ and $u\le2$,
\[
 A_i^\infty\ge(u-t)g_{i-1}(1+b/2),\qquad
 A_{i+1}^\infty-A_i^\infty
 \le\left(b-1+\frac{2}{1+b/2}\right)A_i^\infty\le2-\delta .
\]
Here $a(b)\le13b/20\le 2b/(2+b)$. This proves \eqref{eq:early} at $M+1$.

For an end maximum $HM$ with $H$ nonempty, \eqref{eq:columns} is a moving
sum over the preceding $M$ ranks of $A^H$. A nonpositive window at $i>M$
forces a nonpositive incoming term. Indeed all ranks from two through $p$
are positive and rank one is nonnegative. Until $i=p+M$ a nonnegative
term is discarded, giving \eqref{eq:early}. Later windows contain only
nonpositive terms. This excludes a failure of \eqref{eq:G}. For
\eqref{eq:O}, use the raw differences $f_j(H)-\rho f_{j-1}(H)$ in the same
window at $k>M$. Their sum is zero. From rank two the terms are
positive until the first nonpositive value and nonpositive thereafter,
by lighter \eqref{eq:O}. Rank one is nonnegative. The next window has
nonpositive sum, contradicting $f_{k+1}>\rho f_k$. The symmetry in
\eqref{eq:max} excludes a maximum at either end.

Finally extend $HM$ along the successive prefixes of $HMY$. For each of
them \eqref{eq:early} holds through $i=p+M$. To see this, induct on the
extensions, using the results already proved for $i\le M+1$. At $i\ge M+2$
compare the $M$ columns of \eqref{eq:columns} at $i$ and $i+1$. If $A_i^T\le0$
the new first column is nonpositive by prefix comparison. The positive
part of every other new column is at most the positive part of the preceding
old column, since $T_d$ is a prefix of $T_{d-1}$. Each old negative part
in a column strictly extending $H$ persists with at least its magnitude
by the induction on extensions. The remaining columns form a final block
of copies of $H$. The shift of this block drops the term at $i-M\in[2,p]$,
losing no negative magnitude. Thus the sum cannot increase.

Thus for every split $X=HMY$ in either order, with cuts $p,q$ on $H,Y$,
even after permuting the gaps about the maxima, we have
\begin{equation}\label{eq:cuts}
                          v=k-p>M,\qquad k-q>M .
\end{equation}

\section{Cutting the coefficient sum}\label{sec:rect}
Fix an order $HMY$. Write $h_j=f_j(Y)$ within this section,
$B=(1-\lambda x)F_Y$ and $U_j^Y(l)=\coef j\D_{b,l}P_Y$. The rate $\lambda$
will depend on $Y$ and $v$. We retain only indices up to $n$ in
coefficient sums.

\subsection{The rectangle identity}
In $(1-\lambda x)A^X=(1-\lambda x)A^H+K A^H B+J B$, separate the
terms with $A^H$ index greater than $p$ and those with $B$ index greater
than $v$. They are disjoint since $p+v=k=n-1$. The first group includes
the entire standalone term at rank $n$. As $V^H=Z^H/(1-bx)$, the result is
\begin{equation}\label{eq:rectangle}
 \coef n (1-\lambda x)A^X=
 -\sum_{j=0}^v Z^H_{n-j}U_j^Y(\lambda)
 +\sum_{j>v}B_j L^H_{n-j} + \mathcal R,
\end{equation}
where the remaining rectangle contributes
\begin{equation}\label{eq:R}
 \mathcal R=
 \sum_{i=\max(1,p-M+1)}^p A_i^H
      \sum_{s=0}^{M-1-p+i}B_{v-s}
 +\ind_{p<M}\sum_{s=0}^{M-p-1}w_{p+1+s}B_{v-s},
 \qquad w_l=A_0^H+J_l .
\end{equation}
Indeed when $i\le p$ and $j\le v$ the index of $K$ is positive and
must be at most $M$. The row $i=0$ combines with $JB$.
For $2\le l\le M$, $w_l=1-\delta(G_b)_{l-1}$ is nondecreasing and
nonnegative, since $(G_b)_1=b(1+\gamma_b)-\gamma_b\le1$.
Also $w_l-bw_{l-1}=1-b+\delta\gamma_b$ for $3\le l\le M$.

At any $v>M$ define the ordinary witness rate $\lambda_v$ as the maximum of
\begin{equation}\label{eq:witness}
 \frac{h_i}{h_{i-1}}\quad(i>v),\qquad
 \frac{\sum_{s=0}^{d-1}h_{v-s}}{\sum_{s=0}^{d-1}h_{v-1-s}}
                   \quad(1\le d\le M).
\end{equation}
A ratio with zero denominator is taken as zero. In each such case the
numerator is zero by full support. Define $\lambda$ as the maximum of
$\lambda_v$ and, if $p<M$, the ratio formed using the weights
$w_{p+1+s}$ in the last sum of \eqref{eq:R}, on the same ranks and
their one-step predecessors. Thus $\mathcal R\le0$, and the second sum
of \eqref{eq:rectangle} is nonpositive by $L_i^H\ge0$ through $p$.
The earliest numerator index of the weighted window is
$k-M+1>q+1$ by \eqref{eq:cuts}. Its ratio is at most $t$ by
\eqref{eq:post}. In particular $\lambda>t$ implies $\lambda=\lambda_v$.

\subsection{Small witness rates}
\begin{lemma}\label{lem:low}
If $\lambda\le t$, then $U_j^Y(\lambda)\ge0$ for every $0\le j\le v$.
\end{lemma}
\begin{proof}
For $\lambda\le b$ this follows by expanding
$\D_{b,\lambda}=1+(b-\lambda)x/(1-bx)$ and using $P_Y\ge0$.
Otherwise take
$b<l<\lambda$ and use the fixed-pole comparisons of
Section~\ref{sec:lighter} on $Y$ and $YM$, both lighter than $X$.
Write $A'$ for the test on $Y$. It suffices to show positivity from
rank two through $v$ on either $Y$ or $YM$. Indeed the difference of the
two tests is $\D_{b,l}P_Y$. Where $A'_i>0$ use prefix comparison, and
where $A'_i\le0$ use positivity on $YM$. The two initial coefficients
of the difference vanish since $Y$ is nonempty. Pass to the limit $l\uparrow\lambda$.

If a later ordinary ratio realises $\lambda$, \eqref{eq:post} at the new
rate forces positivity on $Y$. A full window realising $\lambda$ is the
ordinary ratio at $v+1$ on $YM$, with the same consequence there.
Consider a shorter maximising window starting at $r$. Its ordinary ratio
at $r$ is at least $\lambda$, by deleting the first term and using
maximality (trivially for a singleton). Hence $A'_{r-1}>0$, as $r\ge3$.
The window of ordinary differences at rate $l$ has strictly positive sum
\[
 A'_v-b A'_{r-1}+(1-b)\sum_{i=r}^{v-1}A'_i .
\]
If $A'_v\le0$, the interior sum must be positive. The earlier terms
back to $v-M\ge1$ are nonnegative by the sign rule and the rank-one
bound. Thus $\sum_{i=v-M}^{v-1}A'_i>0$, the test at $v$ on $YM$ by
the end-maximum identity \eqref{eq:columns}, also valid at $l$.

For a maximising weighted window of length $d=M-p$, its positive tilted sum is
\[
 w_{p+1} A'_v+(1-b+\delta\gamma_b)\sum_{s=1}^{d-1} A'_{v-s}
                    -b w_M A'_{v-d}.
\]
Here $v-d=k-M>q\ge1$. If $A'_{v-d}\le0$, every raw difference
in the window would be nonpositive by \eqref{eq:post} and the sign rule.
Therefore $A'_{v-d}>0$, and the same argument applies.
\end{proof}

By \eqref{eq:rectangle} this contradicts \eqref{eq:fail} whenever its
positivity assertion applies. We handle the only remaining possibility.

\subsection{Changing both cuts for an ordinary failure}
Suppose $\lambda<\rho<1$ in a failure of \eqref{eq:O}. Put
$\widetilde B=(1-\rho x)F_Y$. Its last positive degree $h$ is at least one.
All its coefficients through $h$ are positive by lighter \eqref{eq:O}
and its first two coefficients. Also $h<v$ because the ordinary ratios
from $v$ are at most $\lambda$. Let $l>h$ be the first index at which
the full $M$-term sum of $\widetilde B$ ending there is nonpositive.
Such an $l\le v$ exists by the choice of $\lambda$. The gain
$(1-\rho x)P_Y$ is nonnegative through $h$ by prefix comparison.
From $h+1$ through $l$ its coefficient is the preceding nonnegative
window minus the current nonpositive entry, by \eqref{eq:max}.
All shorter terminal windows at $l$ are nonpositive as well, by the
single change of sign.

Now $u=k-l\ge p$. Put $\mu=f_{u+1}(H)/f_u(H)$, with the zero convention.
Then $0\le\mu\le1$ by the cut at $b=0$ and lighter \eqref{eq:O}.
The coefficients of $A=(1-\mu x)F_H$ are nonnegative through $u$ and
nonpositive afterwards, again by \eqref{eq:O}. The gain
$(1-\mu x)P_H$ is nonnegative through $u$. For positive $\mu$, approach
it from below and use prefix comparison at those smaller rates, where
the ordinary tests on $H$ are strictly positive through $u$.
For $\mu=0$ this is just $P_H\ge0$.

Take degree $n$ in
\[
 (1-\mu x)(1-\rho x)F_X
 = A(1-\rho x)+\widetilde B(1-\mu x)+K A\widetilde B.
\]
The two outer regions at $u,l$ are nonpositive by the tail signs and the
two gain comparisons just proved. They contain the two standalone terms
since $u,l\ge1$. The remainder is
$\sum_{s=0}^{M-1}A_{u-s}\sum_{d=0}^{M-1-s}\widetilde B_{l-d}\le0$.
Yet at $n=k+1$ the same coefficient is
\[
 f_{k+1}-\rho f_k-\mu(f_k-\rho f_{k-1})=f_{k+1}-\rho f_k>0
\]
by the definition of $\rho$ and the failure of \eqref{eq:O}. This excludes the case.

\section{Combining the two orders}\label{sec:pair}

We may now assume that in every order $\lambda=\lambda_v>t$. In particular
each arm is nonconstant since all the ratios used for a constant profile
are at most one. By permuting the gaps we can place any one at the
right end. The exclusion of end splits and of orders with $\lambda_v\le t$
therefore makes every gap nonempty and nonconstant. For $M=3$ these
gaps are binary, meaning that all their parts are at most two.

For $M\ge4$ give each order of the arms weight $\eta=1/2$. For $M=3$
put a binary gap on the right as $Y$. If $b\ge2/3$, we will use just
this order. For $b<2/3$ give this order weight $3/4$ and the interchanged
order weight $1/4$. Thus in the paired cases the two weights sum to one.
Attach each weight to its right arm. For a paired order define
\begin{equation}\label{eq:gain}
 R=t+\eta(\lambda_v-t),\qquad
 T_j^Y=
 \begin{cases}
 U_j^Y(R), & j\le q,\\
 \eta\,U_j^Y(\lambda_v),&j>q .
 \end{cases}
\end{equation}

\begin{lemma}[Gain comparisons]\label{lem:gain}
In the single order at $M=3$, $b\ge2/3$, one has
$U_j^Y(\lambda_v)\ge0$ through $v$. In every paired order,
$T_j^Y\ge0$ for $0\le j\le v$ with the sole possible exception
\begin{equation}\label{eq:exception}
 j=M+1\le q,\qquad
 (P_Y)_0=\cdots=(P_Y)_{M-1}=0,\qquad (P_Y)_M=(P_Y)_{M+1}=1 .
\end{equation}
\end{lemma}

\begin{lemma}[Neighbouring terms]\label{lem:near}
In the exceptional case \eqref{eq:exception}, with $M+1\le v$,
\[
       \sum_{j=M}^{\min(M+2,v)} Z^H_{n-j}T_j^Y\ge0 .
\]
\end{lemma}

We prove Lemma~\ref{lem:gain} in Sections~\ref{sec:windows}--\ref{sec:high}
and Lemma~\ref{lem:near} in Section~\ref{sec:payment}. First we show that
these are precisely the needed signs.

\begin{proof}[Conclusion of the induction assuming the two lemmas]
The single order immediately contradicts \eqref{eq:fail} in
\eqref{eq:rectangle}. In a paired order, for $j>q$ one has
\[
 -B_j=\lambda_v h_{j-1}-h_j\ge Z_j^Y
\]
by \eqref{eq:Z}, using $A_q^Y\ge0$ at the first step.
Keep from the second sum of \eqref{eq:rectangle} just the indices
$j>\max(v,q)$. All discarded terms and the rectangle are nonpositive.
Multiply the resulting strict inequality by the weight of the order
and add the corresponding inequality with the arms interchanged, using
that order's own witness. In the retained sum from the interchanged order,
put the index of $L^Y$ equal to $j$. Its range is
$0\le j\le\min(v,q)$ since $n=k+1$. Its contribution, with sign reversed,
is at least $(1-\eta)Z^H_{n-j}U_j^Y(t)$.
Together with the first sum this gives
\[
                    \sum_{\text{two orders}}\ \sum_{j=0}^v
                              Z^H_{n-j}T_j^Y<0 ,
\]
using linearity in the rate. Each inner sum is nonnegative by the two
lemmas and $Z^H\ge0$. This contradiction proves both induction statements
and hence Theorem~\ref{thm:main}.
\end{proof}

\subsection{Why the neighbouring terms matter}
For an example take $H=(2,2,2,2,2)$, $Y=(2,2,2,2)$ and $M=3$.
At $b=0$ the two profiles, starting at rank zero, are
\[
\begin{array}{c|rrrrrrrrrrr}
 i&0&1&2&3&4&5&6&7&8&9&10\\ \hline
 f_i(H)&1&1&2&3&5&8&12&14&11&5&1\\
 f_i(Y)&1&1&2&3&5&7&7&4&1&0&0 .
\end{array}
\]
Take $k=11$ to illustrate the sum, independently of any failure assumption.
The cuts are $p=7$, $q=5$, so $v=4$ and $n=12$. The largest witness
on $Y$ is realised by $f_4(Y)/f_3(Y)=5/3$. With $\eta=3/4$ this gives
$R=3/2$. Since $P_Y=x^3+x^4+\cdots$, we have
$U_3^Y(R)=1$ and $U_4^Y(R)=1-R=-1/2$. A test of individual signs
would fail. But $Z_9^H=11-5=6$ and $Z_8^H=14-11=3$, so
\[
 Z_9^H T_3^Y+ Z_8^H T_4^Y=6-3/2=9/2>0.
\]
Lemma~\ref{lem:near} justifies this compensation uniformly, even when
the sum stops at the exceptional rank.

\section{Witnesses and initial gains}\label{sec:windows}

In the proof of Lemma~\ref{lem:gain}, fix a right arm $Y$ and write
$h_i=f_i(Y)$, $C_i=C_i(Y)$, $\ell_i=\ell_i(Y)$, $P=P_Y$.
All statements about the gain are at the common ceiling $M$. For a nonzero polynomial $\ord P$ denotes
the least index with nonzero coefficient.

\subsection{Moving the test to an earlier rank}
For $M<j\le v$ we have
\begin{equation}\label{eq:local}
           \lambda_v\le\lambda_j\le\ell_j\le\ell_{j-1}\le\cdots\le2 .
\end{equation}
A window ending at $j+1$ averages the new ordinary ratio and a shorter
window at $j$, with zero-weight terms omitted. This proves the first
inequality by iteration. Ordinary ratios are bounded by Lemma~\ref{lem:cum}.
A window at $j$ has ratio
$(C_j-C_{j-d})/(C_{j-1}-C_{j-d-1})\le\ell_j$ by that same lemma.
In particular $\ell_v\ge\lambda_v>t\ge1$, so $h_v>0$.
For $1\le i\le M$, $P_i=(2-\ell_i)C_{i-1}$, so
$P_i\ge\lambda_v P_{i-1}$. These early ranks satisfy even
$U_i^Y(\lambda_v)\ge0$ by summing with weights $b^r$.

At any later rank $j$ we may prove a stronger gain inequality by raising
$\lambda_v$ to $\lambda=\lambda_j$ in the rate, since $P\ge0$.
Call the test at $R=t+\eta(\lambda-t)$ the \emph{paired} test. The test at
$R=\lambda$ when $j>q$ will be called the \emph{single} test. In the latter
case $A_j^Y\le0$, so $h_j\le t h_{j-1}$ by \eqref{eq:rec} if $A_{j-1}^Y>0$,
and by \eqref{eq:post} otherwise. No later ordinary ratio exceeds $t$.
In particular
\begin{equation}\label{eq:single}
           j>q\quad\Longrightarrow\quad
 \lambda_j\le\ell_j\le 1+t/2 ,
\end{equation}
since $h_{j-1}\le C_{j-1}/2$.

\subsection{A binary arm at ceiling three}\label{sec:binaryarm}
This subsection proves the whole assertion for $b\ge2/3$. For $b<2/3$
it proves the paired test at $j\ge5$ on any binary right arm, including
the one with weight $3/4$. The single test there will be covered by the
general argument. We use $v$ and $\lambda_v$ directly.

Write $B_0=0,B_1=1,B_{i+2}=B_{i+1}+B_i$. Put
$P^{(2)}=1-(1-x-x^2)F_Y$ and let $s=\ord P^{(2)}$,
the first missing binary weight. By Appendix~\ref{app:binary}, $h_i=B_{i+1}$
for $i<s$, $h_s\le B_{s+1}-1$, and the ordinary ratios are nonincreasing
from $s-1$.

We first show that $(1-\lambda_v x)P^{(2)}$ is nonnegative through $v$.
This is immediate if $v\le s$. For $v\ge s+1$ the ordinary ratios from
$v-2$ on are nonincreasing, so the full three-term window attains
$\lambda_v$. In particular $h_v>0$ and $h_{v-2}/h_{v-3}\ge\lambda_v$.
At $s<i<v$ one has
\[
 P^{(2)}_i\ge (h_{i-1}/h_{i-2})P^{(2)}_{i-1}
                     \ge\lambda_v P^{(2)}_{i-1}
\]
by expanding $P^{(2)}_i=h_{i-1}+h_{i-2}-h_i$ and using ratio order.
At $v$, put $w_i=h_i-\lambda_v h_{i-1}$. Then
$w_{v-2}+w_{v-1}+w_v=0$ and $w_v\le0$, so the required coefficient is
$-2w_v\ge0$.

For the remaining summand $x^3 F_Y$ in $P=P^{(2)}+x^3 F_Y$, let $e$ be
the least even integer at least $v$. We claim $\lambda_v\le r=B_{e+1}/B_e$.
The unrestricted differences $d_i^*=B_{i+1}-r B_i$ obey the Fibonacci
recursion with $d_0^*=1$, $d_e^*=0$. Running it backwards gives
\[
  d_i^*=(-1)^i B_{e-i}/B_e\quad(0\le i\le e).
\]
Thus $d_i^*\le1$ throughout, and $d_i^*\le0$ for $i\ge e$ since
$d_{e+1}^*=-1/B_e$. The actual differences $d_i=h_i-rh_{i-1}$ agree
before $s$. We have $d_s\le d_s^*-1\le0$, hence $d_i\le0$ from $s$
by ratio order. This handles all later ordinary witnesses.

The unrestricted terminal sums at $v$ of lengths one, two and three
are $d_v^*,d_{v+1}^*,2d_v^*$, all nonpositive since $v=e$ or $e-1$.
For $s\ge v$ the actual sums are no larger. For $s\le v-2$ the three
differences are nonpositive separately. At $s=v-1$ use $d_v,d_{v-1}\le0$
and $d_{v-1}+d_{v-2}\le d_v^*\le0$. This proves the claim. Using also
the unrestricted differences at $e=4,6$ gives
\begin{equation}\label{eq:binaryrate}
       \lambda_v\le5/3\quad(v\ge4),\qquad \lambda_v\le13/8\quad(v\ge5).
\end{equation}

Suppose first $b\ge2/3$. Through $i\le v-3$ before $s$, test at $r$.
Each odd term $d_i^*$ has magnitude at most $2/3$ that of its preceding
even term, since $e-i\ge3$. Pairing them in the geometric sum proves
the sign, so it holds also at $\lambda_v$. From $s$ through $v-3$,
if that range is nonempty, the raw differences at $\lambda_v$ are
nonnegative by ratio order and the full window bound. This proves
$U_j^Y(\lambda_v)\ge0$ throughout the required range.

Now $b\le2/3$, $j\ge5$ and $j\le q$. The rate is at most
\[
 (t+3\lambda_v)/4\le 47/32+13b/80\le\min(8/5,3/2+b/8).
\]
In $F_Y/(1-bx)$ the smoothed Fibonacci values through degree three,
as long as they precede $s$, are
$1,1+b,2+b+b^2,3+2b+b^2+b^3$.
The ratio into two is at least $9/5$ and that into three is at least
$3/2+b/8$, by $1-4b+5b^2>0$ and $b(2-5b+7b^2)\ge0$, respectively.
From four on, the raw Fibonacci ratios are at least $8/5$ by the recurrence and the values at four and five.
Raw ratios from $s$ through $v-3$, if present, are at least $\lambda_v$.
Thus the smoothed difference stays nonnegative from degree two through
$v-3$. This proves the paired comparison at $j\ge5$.

\subsection{An auxiliary comparison at pole one}\label{sec:aux}
In all further tests use the following ranges.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Ceiling & Range of $b$ & Cutoff $\Lambda$ & Paired weight for $j\ge M+2$\\
\midrule
$3$ & $[0,2/3]$ & $89/50$ & $1/4$ for a nonbinary arm\\
$\ge4$ & $[0,1]$ & $73/40$ & $1/2$\\
\bottomrule
\end{tabular}
\end{center}
The last column reflects the binary comparison just proved.
The single test always has $\lambda_j\le\Lambda$ by \eqref{eq:single}.

\begin{lemma}\label{lem:aux}
For $1<l\le\Lambda$ and a host $T$ of maximum at most $M$, put
$H_i(T)=\coef i\D_{1,l}(F_T+1/(M-1))$. For $i\ge2$,
\[
                 H_i(T)\le0\quad\Longrightarrow\quad
                 H_{i+1}(T)\le H_i(T).
\]
If $\lambda_j\ge\Lambda$, then $P_i\ge(\Lambda-1)\sum_{r<i}P_r$ for
every $i\le j$.
\end{lemma}
\begin{proof}
Write $\gamma=1/(M-1)$ and $m=\max T$. Empty and constant profiles
are direct. For a nonconstant profile, $H_2=2-(l-1)(2+\gamma)>0$,
and $H_{i+1}-H_i=f_{i+1}-l f_i$ for $i\ge1$. Thus the implication
holds through $i=m$ by Lemma~\ref{lem:centre}.

Induct on length. The positive parts on prefixes are ordered as in
\eqref{eq:appendA}. Although $H_1$ can be negative, it is the same on all
nonempty prefixes and dominates its values on empty or absent ones.
For $i>m$ the last-letter expansion gives
\[
 H_i(T)=\sum_{d=1}^m H_{i-d}(T_d)-(l-1)(1-(m-1)\gamma).
\]
The residual is constant. For $i\ge m+2$ argue as in Section~\ref{sec:early}.
When $H_i(T)\le0$ the incoming first column is nonpositive. Each remaining
positive part is bounded by the preceding old positive part and every
negative magnitude persists in its own column. This works also at $i=m+1$
if $l\le2-1/M$. Indeed the last column starts at rank one, where $H_1\ge0$
on nonempty hosts and $H_2=H_1$ on the empty one.

It remains to treat $i=m+1$ with $l>2-1/M$, so $3\le M\le5$.
Put $A=C_m$, $B=f_{m+1}$, $C=f_{m+2}$, $D=f_m$. Then $A\le2^m$ and
$1\le B<A$. A nonconstant host has weight at least $m+1$, and deleting
the last part of an output of weight $m+1$ leaves a word of weight one
through $m$ which determines that part. A violation would require
\begin{equation}\label{eq:threshold}
     1+B/(A+\gamma)\le l\le\Lambda,\qquad
     l B<C\le(1+B/A)B,
\end{equation}
using Lemma~\ref{lem:cum} for the last inequality. Moreover,
\[
 2D\le A,\qquad (B+1)(A-D)\le AD,\qquad (C+2)D\le(B+1)^2.
\]
Equality in the first bound forces all cumulative ratios through $m$
to be two, so $A=2^m$. For the others, uncap one maximum as in
Lemma~\ref{lem:centre}. The next two heights become $B+1$ and at least
$C+2$, since at least one arm is nonempty. The ratios into ranks two
through $m$ are at least $u=(B+1)/D$. Summing gives
$A-u(A-D)\ge2-u\ge0$. The next ratio gives the third bound.

Let $r=A-B$ and $d=2B-C$. By \eqref{eq:threshold},
\[
 1\le r<A/M,\qquad
 r-r^2/A\le d<\min\left(B/M,\frac{B(r+\gamma)}{A+\gamma}\right).
\]
If $r^2<A$ then $d\ge r$ by integrality. For $r\ge2$ this implies
$B/(A+\gamma)>r/(r+\gamma)\ge2/(2+\gamma)>\Lambda-1$ at each ceiling.
For $r=1$ the middle bound on $D$ forces $2D=A$. Hence $A=2^m$ and
$1\le d<B/M$ gives $A>M+1$, so $A\ge8$. Again
$B/(A+\gamma)\ge7/(8+\gamma)>\Lambda-1$.

If $r^2\ge A$, then $Mr<A\le2^M$ and $r>M$. This leaves only
$M=5$, $r=6$, $A\in\{31,32\}$. Thus $d\ge6-36/31>4$, while
$d<B/5$. Necessarily $A=32$, $B=26$, $d=5$, $C=47$, giving
$14<864/59\le D\le729/49<15$. This last contradiction proves the implication.

For the gain assertion take $l<\Lambda$ tending to $\Lambda$. A later ordinary
witness forces positive $H_i(Y)$ from two through $j$, since otherwise
every later ordinary difference at $l$ would be nonpositive.
A full window does this on $YM$ by its ratio at $j+1$.
For a shorter maximising window starting at $r$, the first ordinary
ratio is at least $\lambda_j$, so $H_{r-1}(Y)>0$. The window's sum of
differences is $H_j(Y)-H_{r-1}(Y)>0$. In each case prefix comparison
or direct subtraction gives $H_i(YM)-H_i(Y)\ge0$ through $j$, with
equality at zero and one. Taking the limit gives the claim.
\end{proof}

\subsection{The first rank past a small ceiling}\label{sec:boundary}
Take $M=3,4,5$ and $j=M+1$. We only need the cases with
$\lambda_j>t$, so $h_j>0$. By \eqref{eq:local} the required rates $R$
are at most $\ell_j\le s=\ell_M$. We have $P_i\ge sP_{i-1}$ through $M$
and
\[
                    P_j=sP_M+(s h_M-h_j)-1 .
\]
If $s h_M-h_j\ge1$, all raw differences at rate $R$ through $j$ are
nonnegative, and so are their geometric sums. Otherwise
$h_j=\lfloor s h_M\rfloor$ by Lemma~\ref{lem:cum}.

Only 34 short integer rows need checking. Start with $(h_0,h_1,h_2)=(1,1,2)$.
For $3\le i\le M$ take all positive integers $h_i\le\ell_{i-1}h_{i-1}$.
Append $h_j$ by the floor formula, requiring $1\le h_j<C_M$ by deleting
the last part. Discard violations of \eqref{eq:O} at any middle rank
$2,\ldots,M$. This uses induction only on the strictly lighter arm $Y$.

Put $B=P_M$, $W=P_{M-1}$, $V=P_{M-2}$ and $C=P_j$.
Since $P_0=P_1=P_2=0$, we have
\begin{equation}\label{eq:front}
 U_j^Y(R)=C-(R-b)Q_M(b),\qquad Q_M(b)=B+bW+b^2V .
\end{equation}
The only row at three satisfies \eqref{eq:exception}. At larger ceilings
the paired weight is $1/2$. Take $r=(1+\ell_j)/2$ and $d=27/40$.
Then $R-b\le r-db$ since $t\le1+13b/20$. Off the exception we check
\[
                  C\ge rB+(rW-dB)_++(rV-dW)_+ .
\]
This suffices on expanding $(r-db)Q_M$, discarding the nonpositive
cubic term and bounding the positive terms by their values at one.

In the single test, later ordinary ratios are at most $t$. Take $r$ to be
the largest of the $M$ window ratios at $j$. Since $r\le s$, the coefficients
$rW-B,rV-W,-V$ after the constant in $(r-b)Q_M(b)$ are nonpositive.
Now $h_j\le t h_M$ implies $b\ge b_0=\max(0,(20/13)(h_j/h_M-1))$.
Check $C\ge(r-b_0)Q_M(b_0)$ whenever $b_0\le b_{\max}$, with $b_{\max}=2/3$
at three and one otherwise.

\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$M$ & Rows & Paired checks & Single checks & Exceptions\\
\midrule
3 & 1 & 0 & 0 & 1\\
4 & 6 & 5 & 4 & 1\\
5 & 27 & 26 & 19 & 1\\
\bottomrule
\end{tabular}
\end{center}
All checks pass. Each exception has $B=C=1$, $W=V=0$ and earlier gains zero.
The pairs $(h_M,h_j)$ there are $(3,5),(7,13),(15,29)$, respectively,
so each single interval is empty. Appendix~\ref{app:check} gives the
reproduction instructions.

\section{Gain comparisons up to the cutoff}\label{sec:rates}
We now treat $j=M+g\le v$ with $g\ge2$, and also $g=1$ for $M\ge6$.
In this section $t<\lambda=\lambda_j\le\Lambda$. Use
\[
 c=\lambda-1,\qquad
 z=\begin{cases}a^{-1}(c),&c\le13/20,\\1,&c>13/20,\end{cases}
 \qquad e=z-b\ge0 .
\]
Thus we can test the right arm at the higher rate using either
\eqref{eq:G} at $z$ or Lemma~\ref{lem:aux}. The point of changing the
pole is to obtain a controlled sequence of signs behind rank $j$.

\subsection{The signs behind the witness}
Use reverse indices within this section. Put
\begin{equation}\label{eq:reverse}
 u_i=\coef{j-i}\frac{F_Y+\gamma_z}{1-zx},\qquad
 A_i=u_i-\lambda u_{i+1},\qquad B_i=h_{j-i}-\lambda h_{j-i-1}.
\end{equation}
In particular $B_i=A_i-zA_{i+1}$ for $0\le i\le M-1$, even at $g=1$.
If a later ordinary ratio realises $\lambda$, then
\begin{equation}\label{eq:later}
 B_0\le0,\qquad A_1,\ldots,A_M\ge0.
\end{equation}
Otherwise take a maximising window of length $d$ at $j$. Then
\begin{equation}\label{eq:band}
 \sum_{i=0}^{l-1}B_i\le0\quad(1\le l\le d),\qquad
 \sum_{i=0}^{d-1}B_i=0,\qquad A_d,\ldots,A_M\ge0.
\end{equation}
The sums follow from maximality. In particular $B_{d-1}\ge0$ by removing
the first step of the window (with equality if $d=1$). Since the window
ratio exceeds one, $h_j>h_{j-d}\ge0$, so $h_{j-d}>0$ by full support.
Approach $\lambda$ by slightly smaller rates, on the curve up to $33/20$
and then at pole one. At those rates the later ordinary step, or the first
step of the maximising window, is strictly positive. The sign and subsequent-ratio rules
force positivity at earlier ordinary indices from two. Take limits.
When $j-M=1$, the missing rank-one sign follows from $M\ge6$ and
$1-(\lambda-z)(1+\gamma_z)\ge0$, using either \eqref{eq:path} or
$(33/40)(6/5)<1$.

\subsection{Two changes of pole}
For the paired test take $R=t+\eta(\lambda-t)$ and $\theta=0$.
For the single test take $R=\lambda$ and $\theta=2$. In the latter
case \eqref{eq:later} cannot be needed, since all later ordinary ratios
are at most $t$. Write
\[
 W_i=\coef{j-i}\frac{P}{1-zx},\qquad
 L=W_0-\lambda W_1=\sum_{i=1}^M A_i-A_0 .
\]
The last equality uses $G_z$ of \eqref{eq:J}, which vanishes in
degrees $j,j-1$. Expanding $(1-Rx)(1-zx)/(1-bx)$ gives
\begin{equation}\label{eq:change}
 U_j^Y(R)=L+(\lambda-R-e)W_1
                 +e(R-b)\sum_{i\ge2} b^{i-2}W_i .
\end{equation}
In the single case apply the same identity with $F_Y+\gamma_z$ in place
of $P$ and $t$ in place of $R$. The result is at most $A_j^Y(b)\le0$
since $\gamma_z\ge\gamma_b$ by \eqref{eq:transport}. Therefore
\begin{equation}\label{eq:singleextra}
      A_0+(\lambda-t-e)u_1+
                      e(t-b)\sum_{i=2}^{4}b^{i-2}u_i\le0 .
\end{equation}
Truncation discards nonnegative terms.

If $\lambda-R>e$, we can finish directly with $L\ge0$ in \eqref{eq:change}.
For \eqref{eq:later} use $A_0\le zA_1$. For \eqref{eq:band} substitute
$A_i=B_i+zA_{i+1}$ successively through $i=d-1$.
Starting with $-1$, the successive multipliers of $B_i$ obey
$w_i=1+zw_{i-1}$, so they are nondecreasing. The final multiplier
of $A_d$ is $w_d\ge0$. Summation by parts and \eqref{eq:band} give
the assertion. Henceforth suppose $\lambda-R\le e$.

\subsection{Truncating the geometric sum}
Retain just $W_2,W_3$ in the sum of \eqref{eq:change}, and add $\theta$
times the left side of \eqref{eq:singleextra} when $\theta=2$. This is
a lower bound. To express it in the $A_i$, let
\[
 w=u_{M+1},\qquad D_0=-1,\qquad D_{s+1}=1+\lambda D_s .
\]
By substitution, for $1\le i\le M+1$,
\[
 u_i=\lambda^{M+1-i}w+\sum_{s=i}^M\lambda^{s-i}A_s .
\]
Also $W_i=\sum_{r=i+1}^{i+M}u_r-u_i+(G_z)_{j-i}$. Thus
\begin{align}
 W_1 &= D_M w+\sum_{s=1}^M D_{s-1}A_s,\label{eq:W1}\\
 W_i &\ge(D_{M+1-i}+T_i)w+\sum_{s=i}^M D_{s-i}A_s
                                  \qquad (i=2,3), \label{eq:WT}
\end{align}
where $T_i$ are local constants, separate from $T_j^Y$ in \eqref{eq:gain}.
Here $T_i w$ is a lower bound for
$\sum_{r=M+2}^{M+i}u_r+(G_z)_{j-i}$. We use the following choices, with
$S_z=[M]_z$ and $d_z=S_z-z^M+zS_z$.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Range & $T_2$ & $T_3$\\
\midrule
$g\ge3$ & $1/2$ & $3/4$\\
$g=2,\ M=3,4$ & $S_z/d_z$ & $(S_z+z^{M-1})/d_z$\\
$g=2,\ M\ge5$ & $1/2$ & $1/2$\\
$g=1,\ M\ge6$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
Indeed, forward coefficients of $(F_Y+\gamma_z)/(1-zx)$ grow by at most
a factor of two. At rank one this follows from $1+z(1+\gamma_z)\le
2(1+\gamma_z)$. Afterwards use $h_i\le2h_{i-1}$ by Lemma~\ref{lem:cum}
and induction in the geometric sum. Since $w$ is at rank $g-1$, this
proves the bounds by halves. At $g=2$, $w=1+z(1+\gamma_z)$,
$u_{M+2}=1+\gamma_z$ and $(G_z)_{M-1}=z^{M-1}/(S_z-z^M)$, giving
the exact second row.

\subsection{A finite set of inequalities}
Collect the coefficients in this lower bound. Define
\begin{align}
 \cc_s={}&1+(\lambda-R-e)D_{s-1}
       +e(R-b)\sum_{i=2}^{\min(s,3)} b^{i-2}D_{s-i}\notag\\
 &+\theta\left((\lambda-t-e)\lambda^{s-1}
       +e(t-b)\sum_{i=2}^{\min(s,4)} b^{i-2}\lambda^{s-i}\right),
                                                   \qquad s\ge1,\label{eq:cs}\\
 E_0={}&\theta-1,\qquad E_s=zE_{s-1}+\cc_s,\qquad
 N_M=\cc_{M+1}-1+e(R-b)(T_2+bT_3).                     \label{eq:N}
\end{align}
Equations \eqref{eq:W1}--\eqref{eq:WT} give exactly
\begin{equation}\label{eq:LB}
               U_j^Y(R)\ge E_0 A_0+\sum_{s=1}^M\cc_s A_s+N_M w.
\end{equation}
The following are the finite signs checked in Appendix~\ref{app:check}.
The cutoff and paired weight in each row are those of Section~\ref{sec:aux}.
\begin{enumerate}[label=(\roman*)]
\item $\cc_s\ge0$ and $E_s-E_{s-1}\ge0$ for $1\le s\le3$ at $M=3$
and for $1\le s\le4$ at $M\ge4$. For $M\ge4$ also $\cc_5\ge\cc_4$.
In all cases $E_1\ge0$. For the paired test on the upper branch $z=1$
this last sign follows from $E_1=e-(\lambda-R)\ge0$.
\item With $g\ge3$ check $N_M\ge0$ at $M=3,4$. With $g=2$ check it
at $M=3,4,5$.
\item With $g=1$, check at $M=6$ that
\begin{equation}\label{eq:g1}
      N_M+\cc_M\left(z-c-\frac{z^M}{[M]_z}\right)\ge0 .
\end{equation}
\end{enumerate}
For $s\ge4$, $\cc_{s+2}-\cc_{s+1}=\lambda(\cc_{s+1}-\cc_s)$
by the recurrence for $D_s$. Hold $b,z,\lambda,R,\theta$ fixed in the
larger-ceiling range. Then $\cc_s$ is nondecreasing from four on, as is
$E_s$, since
$E_{s+1}-E_s=z(E_s-E_{s-1})+\cc_{s+1}-\cc_s$.
The constants $T_2,T_3$ no longer change in the remaining ranges of $M$,
so (ii) extends to all larger ceilings.
For (iii), $w=1+\gamma_z$ and the parenthesis equals $A_M/w$, the
normalised rank-one test. It is nonnegative and nondecreasing in $M$,
so \eqref{eq:g1} extends as well.

Finally, in \eqref{eq:later} we have $\theta=0$ and $-A_0\ge-z A_1$,
leaving coefficient $E_1\ge0$ at $A_1$. In \eqref{eq:band}, expand
$A_i=B_i+zA_{i+1}$ up to $i=d-1$. The first part of the bound becomes
\[
                       \sum_{i=0}^{d-1}E_i B_i+E_d A_d .
\]
It is nonnegative by summation by parts and \eqref{eq:band}. At $g=1$
we can retain $\cc_M A_M$ in either case, even if $d=M$ since
$E_M\ge\cc_M$. Now (ii) or (iii) shows that the entire lower bound
is nonnegative. This proves both tests up to the cutoff.

\notehead{Why a quadratic curve}
Two constraints help explain the choice of $a$. In the paired test at
$M=4$, $g\ge3$, put $b=0$ and let $z$ decrease to zero along
$\lambda=1+a(z)$. Since $D_i\to i-1$, \eqref{eq:N} gives
$N_4/z\to(3a'(0)-1)/2$. Our initial slope makes this limit zero.
At the other end, \eqref{eq:cs} gives, for $\eta=1/2$ and $\theta=0$,
\[
 \frac{\cc_5-\cc_4}{\lambda(2-\lambda)}
  =(\lambda-R)\big(\lambda^2-e(\lambda+b)\big)-eb^2 .
\]
Take $z=1$, $\lambda=1+a(1)$, divide by $e=1-b$ and let $b$ tend to one.
The sign in (i) requires $a'(1)(1+a(1))^2\ge2$.
A linear choice $a(b)=cb$ with $c>0$ cannot meet these uniform bounds.
Rank one at $M=3$, $b=1$ requires $c\le2/3$, giving
$c(1+c)^2\le50/27$. The quadratic in \eqref{eq:path} has
$a(1)=13/20$ and $a'(1)=29/30$. These constraints concern the particular
lower estimate \eqref{eq:LB}.

\section{Gain comparisons above the cutoff}\label{sec:high}
Now $\lambda=\lambda_j>\Lambda$, so by \eqref{eq:single} only a paired
test remains. In this section cumulative ratios and integrality suffice
to control large rates.

\subsection{A bound on successive gains}
At $M+2\le i\le j$ put $s=\ell_{i-1}$, $n=i-M-1$, $B=P_{i-1}$.
Then $s\ge\lambda$ and
\begin{equation}\label{eq:rawP}
 P_i=(2-\ell_i)C_{i-1}-C_n
           \ \ge\ sB+s C_{n-1}-C_n .
\end{equation}
For $M\ge4$ we first deal with $73/40\le s\le943/500$.
Here $C_{i-2}\ge s^{M-1}\ell_n C_{n-1}$. Thus
\[
 P_i-\tfrac53 B
 \ge(s-\tfrac53)(2-s)C_{i-2}-(\ell_n-\tfrac53)C_{n-1}\ge0 .
\]
Indeed $(\ell_n-5/3)/\ell_n\le1/6$, and
$(s-5/3)(2-s)s^3\ge1/6$ at both endpoints and between them
by log-concavity.

For the other values we show $P_i\ge rB-d$ whenever $s\ge s_0$, using
the following constants. All decimals here are exact rationals.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$M$ & $s_0$ & $\alpha_0$ & $r$ & $d$\\
\midrule
$3$ & $89/50$ & $1839/1000$ & $1.5305$ & $0.644$\\
$\ge4$ & $943/500$ & $77/40$ & $s_0-1/(s_0^4-4/\alpha_0)$ & $8/\alpha_0^4$\\
\bottomrule
\end{tabular}
\end{center}
In each row $(2-\alpha_0)\alpha_0^M>1$. Put
\[
  K_0=s^M-M/\alpha_0,\qquad
  \Delta=(2-s)s^M-1,\qquad \alpha=s+\frac{\max(0,\Delta)}{K_0}.
\]
Here $K_0>0$ and $s-1/K_0\ge r$, since $s_0^M-M/\alpha_0$ increases
with $M$ in the second row. We have $\alpha\ge\alpha_0$. Indeed when
$s<\alpha_0$, Bernoulli's inequality gives
\[
 \Delta>(\alpha_0-s)s^M+(s/\alpha_0)^M-1\ge(\alpha_0-s)K_0.
\]
For either relative order,
\[
 (2-\alpha)s^M\le1-M(\alpha-s)/\alpha_0
      \le1-M(\alpha-s)/\alpha\le(s/\alpha)^M.
\]
Thus $(2-\alpha)\alpha^M\le1$.

We claim $Z_r=C_r-\alpha C_{r-1}\le d$ for $r\ge1$. This holds at once
if $\alpha\ge2$. Otherwise $2^{M-1}(2-\alpha)\le2^{M-1}/\alpha^M\le d$.
For $M=3,4$ use $\alpha\ge\alpha_0$. For $M\ge5$ use
$2-\alpha\le1/\alpha_0^M$ and
$(\alpha/2)^M\ge1-M/(2\alpha_0^M)\ge1-5/(2\alpha_0^5)$.
Through $r=M$ the claim follows by $C_{r-1}\le2^{r-1}$. Thereafter use
$P_r\ge0$ and telescope to obtain
\begin{align*}
 Z_r&\le (2-\alpha)C_{r-1}-C_{r-M-1}\\
    &=\big((2-\alpha)\alpha^M-1\big)C_{r-M-1}
        +(2-\alpha)\sum_{a=1}^M\alpha^{a-1}Z_{r-a}\le d .
\end{align*}
The last step is induction, since the weights in the sum are nonnegative
and total at most one by $(2-\alpha)\alpha^M\le1$.

Finally $B=(2-s)C_{i-2}-C_{n-1}\ge\max(0,\Delta) C_{n-1}$ by cumulative
ratio order and nonnegativity. Hence
$C_n-sC_{n-1}=Z_n+(\alpha-s)C_{n-1}\le d+B/K_0$.
Substitute in \eqref{eq:rawP} to get the asserted bound.

For $M\ge4$ this proves
\begin{equation}\label{eq:five}
                        P_i\ge(5/3)P_{i-1}.
\end{equation}
Indeed $rB-d$ is strictly greater than $1,3,4,6$ at $B=1,2,3,4$
respectively, so round upwards. At $B\ge5$, $r-d/5\ge5/3$.
For $B=0$ use nonnegativity. The endpoint and rounding comparisons
are included in the rational verification.

\subsection{The ternary range}
A binary $Y$ has been handled already. If $M=3$ and $Y$ contains a three,
$P$ is a product of at least two gains from nonconstant binary gaps.
Each has order three. Thus through $j=5$ there is nothing to prove.
For $j\ge6$ the prefix comparison of Lemma~\ref{lem:cum}, after appending
enough threes to realise every ternary list of weight at most six, gives
$\ell_j\le\ell_6\le52/28=13/7$ by the three-term recurrence. Consequently
\[
 R=(3t+\lambda)/4\le(3\cdot184/135+13/7)/4<3/2.
\]

The first row of the table gives $P_i\ge(3/2)B$ by integrality for even
$B$ and for $B\ge5$, since $5(0.0305)-0.644>-1/2$. We check that
$B=1,3$ cannot cause a loss. For a binary gap $H$ with ranks $f_i$ let
$p_i=(P_H)_i$ at ceiling three. Then
\[
 p_3=4-f_3\ge1,\qquad p_4=3+f_3-f_4\ge p_3,\qquad p_5\ge f_2=2.
\]
For the middle bound, if $f_3=3$ use $f_4\le5$, and otherwise use
$f_4\le f_3^2/2$ by Appendix~\ref{app:binary}. The last bound is binary
last-letter deletion. If $l=\ord P$, multiplication gives
$P_{l+1}\ge2P_l$. When $P_l=1$, all first coefficients are one,
so $P_{l+2}\ge5$ using the degree-five contributions of two factors
and their two degree-four terms. If $P_l\ge2$ then $P_{l+1}\ge4$.
It follows inductively that the two exceptional input values can occur
only in the first two transitions, where the direct comparisons suffice.
This proves $P_i\ge(3/2)P_{i-1}$ through $j$, hence the required smoothed
sign.

\subsection{The larger ceilings}
Suppose $M\ge4$ and $j\ge M+2$. Write $\bar R=3/2+a(b)/2$, so
$R\le\bar R$. By Lemma~\ref{lem:aux},
$P_j\ge(33/40)\sum_{i<j}P_i$. When $P_{j-1}\ge (5/3)P_{j-2}$
we may combine this with \eqref{eq:five} to obtain
\begin{equation}\label{eq:smooth}
 \sum_{i<j} b^{j-1-i}P_i\le
 P_j\left(\frac{40b^2}{33}+\frac35(1-b^2)+\frac9{25}(b-b^2)\right).
\end{equation}
Indeed the terms before $j-2$ enter with weight at most $b^2$.
The bracket times $\bar R-b$ is at most one by Appendix~\ref{app:check},
giving $U_j^Y(R)\ge0$.

The premise holds automatically at $j\ge M+3$. For $j=M+2$, the
estimate $P_{M+1}\ge\ell_M P_M-1$ follows as in \eqref{eq:rawP}.
Rounding $(73/40)P_M-1$ up at $P_M=1,\ldots,6$, and using the real
bound thereafter, leaves just $(P_M,P_{M+1})=(1,1),(2,3)$ where the
premise can fail. Then $P_{M+2}\ge2,6$ respectively by
\eqref{eq:rawP} with $n=1$. The sum on the left of \eqref{eq:smooth}
is at most $1+b$ or $3+2b+b^2$, respectively, by the early ratio bound
on $P$. The two products with $\bar R-b$ are at most $2,6$.

For completeness consider $j=M+1$ at the remaining ceilings $M\ge6$.
Put $s=\ell_M$, $B=P_M$, $C=P_{M+1}$. Then $C\ge sB-1$. Now $Q_M(b)=\sum_{i=1}^M b^{M-i}P_i\le sB/(s-b)$
by the earlier gain ratios. Thus
\[
 U_j^Y(R)\ge\frac{s(s-t)}{2(s-b)}B-1 .
\]
For $B\ge6$ this is nonnegative. Indeed $6s(s-t)-2(s-b)$ increases
with $s\ge73/40$ and is concave in $b$. At $s=73/40$ it is positive
at $b=0,1$. For $B=2,3,4,5$, the lower bounds on $C$ are $3,5,7,9$
and the corresponding upper bounds on $Q_M$ are
\[
                    2+b,\qquad 3+b,\qquad 4+2b+b^2,\qquad 5+2b+b^2
\]
by rounding earlier gains down. Their products with $\bar R-b$ are
at most the stated bounds on $C$ by Appendix~\ref{app:check}. At
$B=0$ the assertion is immediate, and at $B=1$ only $C=1$ can lose.
This is \eqref{eq:exception}. The proof of Lemma~\ref{lem:gain} is complete.

\section{The exceptional coefficient and its neighbours}\label{sec:payment}

We prove Lemma~\ref{lem:near}. Set
\[
 D=\begin{cases}
 1/2+a(b)/4-b, & M=3,\\
 t/2-b, & M\ge4,
 \end{cases}
 \qquad L=2-(1+D)(1+b).
\]
On the relevant ranges $0\le L\le1/2$ and $D\le\min(1/2,1-b)$.
Appendix~\ref{app:check} lists
the univariate tests used in this section.

\subsection{The three coefficients on the right}
In \eqref{eq:exception}, put $N=2^{M-1}$. The gain formula yields
\[
 C_{M-1}=N,\quad h_M=N-1,\quad h_{M+1}=2N-3,\quad C_{M+1}=4N-4 .
\]
For $M=3$ the exceptional arm must be binary, since a three in it
would give gain of order at least six. Therefore
$\lambda_v\le5/3$ by \eqref{eq:binaryrate}. For $M\ge4$ use
$\lambda_v\le2$. In either case $R-b\le1+D$ for the actual rate
in \eqref{eq:gain}. Hence $T_M^Y=1$ and $T_{M+1}^Y=1+b-R\ge-D$.
If $D\le0$ there is no loss.

At $M+2\le v$ we claim $T_{M+2}^Y\ge L$. When this rank is paired,
use \eqref{eq:rawP} with $s=\ell_{M+1}=(4N-4)/(2N-1)$ to get
$P_{M+2}\ge2s-2>1$. The coefficient is at least
$2-(R-b)(1+b)\ge L$. If $q=M+1$, then $h_{M+2}\le t h_{M+1}$, so
\[
             P_{M+2}\ge(2-t)(2^M-3).
\]
This gives at least four at $M=3$ and five at $M\ge4$ by integrality.
At three, $\eta\ge1/4$ and $(5/3-b)(1+b)\le16/9$, giving at least
$(4-16/9)/4=5/9$. At larger ceilings use $(2-b)(1+b)\le9/4$
and $\eta=1/2$.

Now put $i=k-M$ and write $Z=Z^H$. We have $i\ge p+1$ and
$i>q\ge M+1$. If $v=M+1$ then $Z_{i-1}=Z_p=0$. Thus in every case
with $D>0$ the required inequality follows from
\begin{equation}\label{eq:payment}
                         Z_{i+1}+L Z_{i-1}\ge D Z_i .
\end{equation}

\subsection{The ratios on the left}
In the rest of this section let $h$ denote the ranks of $H$.
Suppose $Z_i>0$. Then $h_{i-1}>0$. Write $y=h_i/h_{i-1}$ and
$u=h_{i+1}/h_i$ with the usual zero convention. We have
\[
 Z_i\le(t-y)h_{i-1},\qquad Z_{i+1}=(t-u)h_i.
\]
If $y<1$, lighter \eqref{eq:O} gives $u\le y$ and $Z_{i+1}\ge y Z_i$.
The last inequality also holds for $y\ge1$ and $u\le1$.

If $y\ge1$ and $u>1$, then $u\le t$ by \eqref{eq:post}.
Approach $u$ from below at fixed pole $b$. The fixed-pole comparison
forces $\coef i\D_{b,u}(F_H+\gamma_b)\ge0$. With
$Q=(F_H+\gamma_b)/(1-bx)$ this gives $h_i\ge(u-b)Q_{i-1}$
and $V_i^H\le(t-u)Q_{i-1}$. Hence
\[
          Z_{i+1}\ge(u-b)V_i^H\ge(1-b)Z_i\ge D Z_i.
\]
This leaves only $0\le y<D\le1/2$.

\subsection{Two short falling steps}
By Appendix~\ref{app:fall}, apart from seven explicit rows,
\begin{equation}\label{eq:fall}
                    h_{r-1}\ge2(h_r-h_{r+1}).
\end{equation}
First suppose the bound holds at $r=i-1$ and, if $i=p+2$, at $r=i-2$.
At $i=p+1$ we have $h_{i-1}>\delta h_{i-2}$ by positivity at $p$.
This contradicts $2\delta(1-y)>1$ since $2\delta(1-D)\ge1$.
At $i=p+2$ we have
\begin{align*}
 Z_{i-1}=V_{i-1}^H
 &\ge\delta(h_{i-2}+b h_{i-3})-h_{i-1}\\
 &\ge \big(2\delta(1+b-(1+2b)y)-1\big)h_{i-1}.
\end{align*}
At $i\ge p+3$, use $Z_{i-1}=t h_{i-2}-h_{i-1}$ for the same bound,
since $t(1-y)-\delta(1+b-(1+2b)y)=b(1-\delta)+b(2\delta-1)y\ge0$.
As $Z_{i+1}\ge y Z_i$, it suffices to show
\[
          (y-D)(t-y)+L\big(2\delta(1+b-(1+2b)y)-1\big)\ge0.
\]
This is concave in $y$, and the endpoint signs at $0,D$ are among the
polynomial checks.

Finally $i\ge M+2\ge5$. At an exception to \eqref{eq:fall} at $i-1$,
the possible triples $(h_{i-1},h_i,h_{i+1})$ with $y<1/2$ are
$(3,1,0),(4,1,0),(13,6,1),(18,7,1)$. Except for $(4,1,0)$,
$h_i-h_{i+1}\ge(h_{i-1}-h_i)/2$. Since
$D(t-y)\le D(2t-1)(1-y)\le(1-y)/2$, $Z_{i+1}$ alone suffices.
At $(4,1,0)$ the two preceding heights are $3,5$ in chronological
order. The bound $\delta(5+3b)\ge4$ excludes $i=p+1$. Use
$Z_{i-1}\ge\delta(5+3b)-4$ if $i=p+2$, or $Z_{i-1}=5t-4$ otherwise.
Both choices give \eqref{eq:payment} by the listed signs.

An exception at $i-2$ need only be considered for $i=p+2$.
Write $(A,B,C,E)=(h_{i-3},h_{i-2},h_{i-1},h_i)$. Here $h_{i+1}=0$.
The bound $Z_{i-1}\ge\delta(B+bA)-C$ reduces \eqref{eq:payment} to
\[
                 L\big(\delta(B+bA)-C\big)+tE-D(tC-E)\ge0
\]
for the last six rows of the table in Appendix~\ref{app:fall}. All pass.
This proves Lemma~\ref{lem:near}.

\section{Geometric rescaling}\label{sec:rescale}

The two ratio bounds used in the proof give a sharp consequence for
each individual host. Write $N=\wt X$ and $f_k=f_k(X)$.

\begin{corollary}\label{cor:rescale}
Let $q\ge0$. If $f_0,\ldots,f_N$ are all one, the coefficients of $F_X(qx)$
are unimodal for every $q$. Otherwise they are unimodal exactly for
\[
             0\le q\le\tfrac12 \qquad\mathrm{or}\qquad q\ge1 .
\]
\end{corollary}
\begin{proof}
The all-one case gives a geometric sequence, with $q^0=1$. Every other host
has at least two positions and some part at least two. Thus $(1,1)$ and $(2)$
both fit. For $1/2<q<1$ the first three coefficients give $1>q<2q^2$.

For $0\le q\le1/2$ the coefficients are nonincreasing by $f_0=f_1=1$
and $f_k\le2f_{k-1}$ for $k\ge2$ from Lemma~\ref{lem:cum}.
For $q\ge1$ the first step is nondecreasing. At the first nonincrease
into a rank $k\ge2$ through $N$, if one occurs, we have
$f_k/f_{k-1}\le1/q\le1$. By \eqref{eq:O} all subsequent ratios of the
counts are at most $1/q$.
\end{proof}

More generally, $f_kw_k$ is unimodal for any positive nondecreasing
log-concave sequence $w_0,\ldots,w_N$. At the first nonincrease from
rank two onwards the count ratio is at most one. From then on both
the count ratios and the weight ratios are nonincreasing.

In the terminology of Levit \cite[pp.~1--2, 19]{Levit}, the reversed
sequence $a_i=f_{N-i}$ is \emph{barrier log-concave}. At an internal
index with $a_{i+1}>a_i$, it satisfies $a_i^2\ge a_{i-1}a_{i+1}$.
Indeed this is \eqref{eq:O} at $k=N-i$, since a strict fall into
rank one is impossible. Reversal turns $q\ge1$ into a downward
rescaling by $1/q$, up to a constant factor. Levit uses the corresponding
ratio argument for independence sequences of forests.

\appendix
\section{Binary hosts}\label{app:binary}

Throughout this appendix write $[r]=1+x+\cdots+x^{r-1}$, with $[0]=0$.
Write $B_i$ as in Section~\ref{sec:binaryarm}.
The unrestricted binary counts are $B_{i+1}$, by deleting the last part.
For a nonempty binary host $X$ let $q$ be the first weight at which a
binary word is missing. Then
\[
 q=\ord P_X^{(2)},\qquad P_X^{(2)}=1-(1-x-x^2)F_X .
\]
Indeed the reciprocal of $1-x-x^2$ is the unrestricted series, and
$P_X^{(2)}$ is the gain from appending a two.

\subsection{Ratios after the first missing word}
\begin{lemma}\label{lem:fib}
On a nonempty binary host the ordinary ratios are nonincreasing from
rank $q-1$ onwards.
\end{lemma}
\begin{proof}
Ratios are understood through the support with a zero for the next step.
Since $f_q\le B_{q+1}-1$, Cassini's identity gives
\begin{equation}\label{eq:cassini}
 \frac{f_q}{f_{q-1}}\le\frac{B_{q+1}-1}{B_q}
 \le\min\left(\frac{B_q}{B_{q-1}},\frac{B_{q+2}}{B_{q+1}}\right).
\end{equation}
Here $B_{i+1}B_{i-1}-B_i^2=(-1)^i$ by induction.
We must exclude a ratio increase at $k$ to $k+1$ for $q\le k<\wt X$.

Induct on weight. Constant profiles are immediate. For any nonconstant
profile permute the unit gaps by \eqref{eq:max} to present
$X=H\,2\,1^g$ with a shortest gap last. Then $H$ is nonempty, even
when there is only one two. Write $h_i=f_i(H)$ and
$s=\ord P_H^{(2)}$. As $P_{1^g}^{(2)}=x^{g+1}+x^2[g+1]$,
\begin{equation}\label{eq:binaryjoin}
 F_X=[g+1]+(x^{g+1}+x^2[g+1])F_H,\quad
 q=\begin{cases}s+1,&g=0,\\s+2,&g\ge1.\end{cases}
\end{equation}
At an increase of the ratios put $\rho=f_k/f_{k-1}$ and
$A_i=h_i-\rho h_{i-1}$. When $g=0$ we obtain
$A_{k-2}+A_{k-1}=0$ and $A_{k-1}+A_k>0$. This is impossible by ratio
order on $H$ from $s-1\le k-2$, since the terms in that range can only
change sign from positive to nonpositive.

Suppose $g\ge1$. Now $s\ge2$ and $k\ge s+2$. We show $A_{k-1}\le0$. Otherwise, by induction,
$\rho<h_s/h_{s-1}$ and all $A_i$ from $s-1$ to $k-1$ are positive.
If $k\le g+1$, \eqref{eq:binaryjoin} gives
\[
 0=1-\rho+\sum_{i=0}^{k-2}A_i
     =B_{s+2}-\rho B_{s+1}+\sum_{i=s}^{k-2}A_i>0
\]
by \eqref{eq:cassini} on $H$. This formula at $k=g+1$ uses $h_0=1$.
If $k\ge g+2$, put $j=k-g-2$. Then
\[
                       0=\sum_{i=j}^{k-2}A_i+A_{j+1}.
\]
For $j\ge s-1$ all terms are positive. Otherwise the terms below $s$
with the repetition sum to $B_{s+2}-\rho B_{s+1}>0$ by the Fibonacci
recurrence. This proves $A_{k-1}\le0$.

For $k\le g+1$ the next tilted difference on $X$ is at most $A_{k-1}$,
by subtracting consecutive expressions from \eqref{eq:binaryjoin}
(at $g+2$ one uses $h_1=1$). For $k\ge g+2$ subtraction gives
\[
               0<A_{k-1}-(A_j+A_{j+1}-A_{j+2}).
\]
The parenthesis is the coefficient of $(1-\rho x)P_H^{(2)}$ at $j+2$,
hence nonnegative if $j+2\le s$. Otherwise $j+1\ge s$. The positive
next window forces $A_{j+1}>0$ by ratio order. Thus $A_j>0$, and,
writing $r_i=h_i/h_{i-1}$, we have
\[
 A_{j+2}\le r_{j+1} A_{j+1},\qquad
 A_{j+1}\le r_j A_j,\qquad
 r_{j+1}\le 1+1/r_j .
\]
The first two use the nonincreasing ratios on $H$ and the third uses
$h_{j+1}\le h_j+h_{j-1}$. These give $A_{j+2}\le A_{j+1}+A_j$,
the last contradiction.
\end{proof}

All predeficit Fibonacci ratios from two exceed one. Thus
Lemma~\ref{lem:fib} implies \eqref{eq:O}.

\subsection{The geometric comparison at ceiling three}
For \eqref{eq:G} we may assume $X$ nonconstant, so $q\ge3$.
Use the test of \eqref{eq:path} with $M=3$ on unrestricted binary
counts. Put $D=1+b+b^2-b^3$, $c=\delta/D\in(0,1]$ and
\[
 A_i^*=\coef i\D_{b,t}\left(\frac1{1-x-x^2}+\frac{b^3}{D}\right).
\]
We have $A_1^*\ge0$ and $A_2^*\ge2-t\ge7/20$ as before. Since
$t\le1+13b/20$,
\[
 A_3^*=bA_2^*+3-2t\ge1-3b/10-13b^2/20\ge1/20 .
\]
When $b\le5/6$ we have $t\le3/2$. The Fibonacci ratios from two are
at least $3/2$ and \eqref{eq:rec} gives strict positivity from two.

Suppose $b\ge5/6$. Multiplying the tested series by $1-x-x^2$ gives
\[
        A_n^*=A_{n-1}^*+A_{n-2}^*-c b^{n-1}\qquad(n\ge3)
\]
since $b^2(1+\gamma_b)-(1+b)\gamma_b=b^2/D$. If \eqref{eq:G} fails,
take the first $i\ge2$ with $A_i^*\le0<A_{i+1}^*$, so $i\ge4$.
Two backward steps give $A_{i-1}^*>c b^i$ and
$A_{i-2}^*<c b^{i-1}(1-b)\le1/6$, excluding $i=4$. Two more give
\begin{align*}
 A_{i-3}^*&>c b^{i-2}(1-b+2b^2)>0,\\
 A_{i-4}^*&<c b^{i-3}(1-b+2b^2-3b^3)<0,
\end{align*}
since $1-b-b^2(3b-2)\le1/6-25/72$. This contradicts $A_1^*\ge0$
if $i=5$ and gives an earlier failure otherwise.

The actual test agrees with this one before $q$ and is smaller at $q$.
Thus \eqref{eq:G} holds at every index $2\le i<q$.
If $A_{q-1}\le0$, then $A_q^*\le0$ and the new recursion gives
$A_{q+1}^*\le A_q^*\le b A_q^*$. Hence $B_{q+2}\le t B_{q+1}$ by
\eqref{eq:rec}, so $f_q\le t f_{q-1}$ by \eqref{eq:cassini}.
A failure at $i\ge q$ would give $f_{i+1}>t f_i$. By Lemma~\ref{lem:fib}
all ordinary differences from $q$ to $i+1$ are positive. Hence
$A_{q-1}>0$ and \eqref{eq:rec} gives $A_i>0$, a contradiction.
This proves the binary base.

\section{A bound on falling ranks}\label{app:fall}

Let $B=2-2x+x^2$. For $r\ge1$ the coefficient of $BF_X$ at $r+1$ is
$f_{r-1}-2(f_r-f_{r+1})$. For every nonconstant profile these
coefficients are nonnegative apart from the following table.
All exceptions have maximum two. Write $N=\wt X$. The first column
lists the sorted lengths of the runs of ones between twos, including
the two end gaps and all zeros.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Gaps & $r$ & $(f_{r-1},f_r,f_{r+1},f_{r+2})$\\
\midrule
$(0,1)$ & $N-1$ & $(1,2,1,0)$\\
$(1,1)$ & $N-1$ & $(2,3,1,0)$\\
$(1,l)$ with $l\ge2$, or $(0,0,1)$ & $N-1$ & $(3,3,1,0)$\\
$(0,1,1)$ & $N-1$ & $(5,4,1,0)$\\
$(1,1,1)$ & $N-2$ & $(5,8,5,1)$\\
$(0,1,1,1)$ & $N-2$ & $(13,13,6,1)$\\
$(1,1,1,1)$ & $N-2$ & $(21,18,7,1)$\\
\bottomrule
\end{tabular}
\end{center}
In the fourth row $f_{r-2}=3$.

\subsection{Two identities and the possible negative entries}
Write $C_H=BF_H$ within this appendix. For a maximum $M\ge2$,
\eqref{eq:max} in the two orders gives
\begin{equation}\label{eq:twovec}
\begin{aligned}
 C_{HMY}&=2+(3x^2+2x^3+\cdots+2x^M)F_Y+(C_H-2)P_Y\\
        &=C_{HM}+(BP_H)(F_Y-1).
\end{aligned}
\end{equation}
At $M=2$ the terms after $3x^2$ in parentheses are absent. Thus if
$C_H$ is nonnegative then so is $C_{HMY}$, since $(C_H)_0=2$.
It also suffices to have $C_{HM}\ge0$ and $BP_H\ge0$.

We list the vectors $C_H$ for nonempty constant profiles and the indicated
exceptions. A digit string in the first column gives sorted gaps.
The notation $a^{[n]}$ means $n$ copies of $a$ in a vector.
Use zeros beyond both ends.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Type of $H$ & Coefficients from degree zero\\
\midrule
Constant of weight $d\ge1$ & $2,0,1^{[d-1]},-1,1$\\
$01$ & $2,0,3,-1,0,1$\\
$11$ & $2,0,3,3,-2,1,1$\\
$(1,l)$ with $l\ge2$ & $2,0,3,3,2,3^{[l-2]},-1,1,1$\\
$001$ & Same as $(1,2)$\\
$011$ & $2,0,3,3,6,1,-1,2,1$\\
$111$ & $2,0,3,3,6,9,-1,0,3,1$\\
$0111$ & $2,0,3,3,6,9,15,8,-1,3,4,1$\\
$1111$ & $2,0,3,3,6,9,15,24,7,-1,6,5,1$\\
\bottomrule
\end{tabular}
\end{center}
These and the ordinary counts above follow by multiplying \eqref{eq:binaryjoin}.
In particular a single two with gaps $a,b$ gives
$F_{1^a\,2\,1^b}=[a+b+2]+x^2[a+1][b+1]$.
For $(1,l)$ with $l\ge2$ the ordinary vector is $1,1,2,3^{[l]},1$.

In each displayed vector $C$ the sole negative term has index $s\ge\wt H-1$.
Three properties follow directly.
\begin{enumerate}[label=(\roman*)]
\item Every three consecutive entries have nonnegative sum. So does every
longer interval, by taking three terms containing $s$ if necessary.
\item If $\wt H\ge2$, then $C_{s-1}+2C_s+C_{s+1}\ge0$.
\item For $i\ge3$ we have $C_i\le C_{i-1}+C_{i-2}+C_{i-3}$ except at
$i=4$ for a constant profile of weight two, with deficit one.
\end{enumerate}
Each check uses at most four consecutive entries. Extending a constant
run of length four adds only an all-equal window and shifts its right boundary.
In (iii) the last one of the constant family follows $1,1,-1$ at $d\ge3$,
$0,1,-1$ at $d=2$, and $2,0,-1$ at $d=1$. For $(1,l)$ the run of threes
starts after $3,3,2$. Immediately before the negative term there are two
entries of at least two, which suffice for both final ones.

\subsection{Binary hosts}
Induct on the number of twos. With none the profile is constant.
Otherwise choose a \emph{largest} gap $g$ last. The polynomial identity
in \eqref{eq:binaryjoin} holds for any gap by \eqref{eq:max}, so
\[
 C_{H\,2\,1^g}=B[g+1]+(x^{g+1}+x^2[g+1])C_H .
\]
If $H$ is empty, the gaps $(0,g)$ give a constant at $g=0$ and row
$01$ at $g=1$. For $g\ge2$ the vector is $2,0,3,1,2^{[g-2]},0,0,1$.
At $\wt H=1$ we obtain $11$ or $(1,g)$ with $g\ge2$.

Let $\wt H\ge2$. By \eqref{eq:twovec} we need only consider $C_H$ in
the table. At $g\ge2$ the term $x^2[g+1]C_H$ is nonnegative by (i).
The sole loss of $B[g+1]$ at $g+1$ is covered by the constant two of
$C_H$ shifted to that degree. At the negative index of $x^{g+1}C_H$,
the other product contributes the sum from $s-1$ through $s+g-1$,
at least $-C_s$ by (ii).

For $g\le1$ all gaps are zeros and ones. The only constant parent of
weight at least two is then the singleton two with gaps $00$.
For $g=0$ we need only $000$, with vector $2,0,3,1,0,0,1$.
For $g=1$ direct substitution gives
\[
\begin{array}{c|cccccccc}
 H &00&01&11&001&011&111&0111&1111\\ \hline
 \text{new type} &001&011&111&+&0111&1111&+&+
\end{array}
\]
where the three plus signs denote the nonnegative vectors
\begin{gather*}
 2,0,3,3,6,9,7,0,1,3,1,\\
 2,0,3,3,6,9,15,24,39,31,6,5,11,6,1,\\
 2,0,3,3,6,9,15,24,39,63,38,5,11,16,7,1.
\end{gather*}

\subsection{A maximum of at least three}
Proceed by induction on weight for nonconstant hosts. Split at a
maximum $M\ge3$. If either arm has nonnegative vector, put it first
and use \eqref{eq:twovec}. Otherwise every nonempty arm has a vector
in the table. Put a nonempty arm $H$ first. The initial entries of
$C_{HM}$ are $2,0,3$. At $i\ge3$ its entry is the sum of the preceding
$M$ entries of $C_H$. Hence $C_{HM}\ge0$ by (i).

For $BP_H=C_{HM}-C_H$ use (iii). Through degree $\wt H+2$, the terms
beyond the first three in each sum have indices at most $\wt H-2$, hence
are nonnegative. Later $C_H$ vanishes. For $M\ge4$ the extra term $C_0=2$
also covers the deficit in (iii). Thus \eqref{eq:twovec} proves the result
except at $M=3$ with $H$ constant of weight two. If $Y$ is empty,
$C_{HM}\ge0$ suffices. Otherwise exchange arms if possible. Two constant arms
of weight two give the same polynomial as $(1,1,3,1,1)$, with filtered
vector $2,0,3,5,6,4,0,2,1,1$. This proves the classification.

\section{Exact finite arithmetic}\label{app:check}

The only computer calculations needed are the 34 short integer rows of
Section~\ref{sec:boundary} and the polynomial signs below. All inputs
are given by the paper. The accompanying programs use exact integers
and rationals and only the standard library of Python 3.9 or later.

\subsection{Polynomial signs}
On any interval $[l,r]$ substitute $l+(r-l)X$, $0\le X\le1$.
For bivariate polynomials work with $0\le X,Y\le1$.
If $\sum p_{ij}X^iY^j$ has bidegree $(m,n)$, check
\begin{equation}\label{eq:bernstein}
 \sum_{i\le r,\,j\le s}p_{ij}
 \frac{\binom ri\binom sj}{\binom mi\binom nj}\ \ge0
           \qquad(0\le r\le m,\ 0\le s\le n).
\end{equation}
These are the coefficients in the nonnegative basis
$\binom mr X^r(1-X)^{m-r}\binom ns Y^s(1-Y)^{n-s}$, by inserting the
binomial expansions of $1=(X+1-X)^{m-i}(Y+1-Y)^{n-j}$.
The univariate case uses $n=0$, and the zero polynomial needs just
one zero coefficient.

For \eqref{eq:cs}--\eqref{eq:g1} use both tests on each of the following
squares. The entries give $(z,b,c)$, with $\lambda=1+c$. On every
lower or middle square $c=a(z)$. On the upper squares $z=1$.
\begin{center}
\begin{tabular}{@{}llccc@{}}
\toprule
$M$ & Region & $z$ & $b$ & $c$\\
\midrule
$3$ & Lower  & $2X/3$ & $zY$ & $a(z)$\\
    & Middle & $(2+X)/3$ & $2Y/3$ & $a(z)$\\
    & Upper  & $1$ & $2Y/3$ & $13/20+13X/100$\\
$\ge4$ & Lower & $X$ & $zY$ & $a(z)$\\
    & Upper & $1$ & $Y$ & $13/20+7X/40$\\
\bottomrule
\end{tabular}
\end{center}
These cover all the required $b\le z$. Use $\eta=1/4$ at three
and $1/2$ otherwise for the paired tests. Multiply $N_M$ by $d_z$
in the exact $g=2$ row of the table in Section~\ref{sec:rates} and
\eqref{eq:g1} by $[6]_z$ at $M=6$. Both multipliers are positive.
Use (i)--(iii) there, omitting the direct upper paired $E_1$ comparison
as explained there.

For the upper interval use one minus the bracket of \eqref{eq:smooth}
times $\bar R-b$, and the six bounds on products with $\bar R-b$
in Section~\ref{sec:high}. For Section~\ref{sec:payment}, on each of
the two ranges of $b$, the full list of nonnegative polynomials is
\begin{gather*}
 L,\qquad 1/2-L,\qquad 2\delta(1-D)-1,\qquad
 L(2\delta(1+b)-1)-Dt,\\
 2\delta(1+b-(1+2b)D)-1,\qquad 1/2-D(2t-1),\qquad \delta(5+3b)-4,\\
 L(\delta(5+3b)-4)+t-D(4t-1),\qquad L(5t-4)+t-D(4t-1),\\
 L(\delta(B+bA)-C)+tE-D(tC-E)
 \quad\text{for the last six rows of the falling-rank table.}
\end{gather*}
\subsection{Reproduction}
Run \code{python -I -B compare.py} in the \code{certificates} directory
of the companion project. A failed comparison raises an error. The programs check
108 polynomials for the gain expansion, seven for the upper interval
and 30 for the neighbouring terms. This gives 145 polynomials with
3,297 nonnegative coefficients in \eqref{eq:bernstein}.

The first implementation, \code{verify.py}, uses sparse polynomials and
\eqref{eq:bernstein} directly. The second, \code{independent.py}, recovers
the polynomials by exact interpolation of coefficient responses. It
homogenises with $X=u/(1+u)$ and $Y=v/(1+v)$. After clearing denominators
the resulting coefficients are the entries of \eqref{eq:bernstein}
multiplied by the two positive basis binomials. The comparison script
checks equality of the polynomial lists with multiplicities on grids
exceeding the degrees in both variables. It then compares the rational
coefficients in \eqref{eq:bernstein} individually. The file \code{Signs.tsv}
records them as integer numerators with one denominator per polynomial,
in order of $(r,s)$ with $s$ varying fastest. There are 330 zeros and
the smallest positive entry is $2/2025$.

For Section~\ref{sec:boundary} the first implementation uses the recursive
bounds there. The second tests the Cartesian product of the individual
bounds $1\le h_i\le2^{i-1}$ for $3\le i\le j$ and filters the rows by
the stated inequalities. It checks all four choices in the two positive
parts, and every window separately in the single test. The programs agree
on the 34 rows, 31 paired checks and 23 single checks with 111 windows.
The file \code{Rows.tsv} records these rows. The smallest margins in the
two comparisons are $1/20$ and $1/3$, both at $(1,1,2,2,2,2,2)$.

The ceiling tests in Section~\ref{sec:rates} are base indices of monotone
inequalities. Each polynomial certificate applies to a whole closed square.
The small integer rows cover every arm requiring that check by necessary
conditions alone. Thus the calculation is independent of the length and
total weight of the host.

\newpage
\section*{Research and verification}\label{sec:verification}
\addcontentsline{toc}{section}{Research and verification}
\noindent\textbf{Contributions.}
Baris Ari selected the problem and directed the BarisLabs project,
including the requirements for independent checks and formal verification.
OpenAI Codex agents developed the mathematical argument, wrote the programs,
formalised the results in Lean and drafted the manuscript. Separate AI
agents reviewed the argument and the formalisation. One reconstructed
the finite arithmetic independently. The manuscript has not undergone
human peer review.

\notehead{Formal statement}
The companion project \href{https://github.com/barislabs/vatter-unimodality/releases/tag/v1.0.0}{\code{barislabs/vatter-unimodality}}, version~1.0.0,
uses Lean~4.33.1. In \code{lean/VatterResult.lean},
\code{Vatter.wordsOfWeight\_ordinary} proves \eqref{eq:O} for the natural
counts. The theorem \code{Vatter.fold\_rank\_unimodal} expresses the
unimodality conclusion using finite sets, with no project definitions
in its statement. The proof computes no ranks from external tables.
Lean checks its own local estimates, some by arguments that differ from
the ones in the text. The audit uses only the standard axioms
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.

\par\smallskip
\notehead{Sources and scope}
For the maximum decomposition and the starting point of the cumulative
comparison we used \cite{ZZ}, version~2. We consulted the earlier papers
\cite{Chen,Z} directly in preparing the historical account.
The reports \cite{Flare,Reimu,Seven,Yonezu} are cited for their stated
scope. None of their computational results is assumed here.
\end{document}